\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm,enumitem,booktabs}
\usepackage[letterpaper,textwidth=6.20in,textheight=9.10in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing,fit}
\definecolor{ink}{HTML}{173754}
\definecolor{teal}{HTML}{006B65}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,parsep=0pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\bw}{bw}

\newcommand{\eps}{\varepsilon}
\newcommand{\N}{\mathbb N}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={The Loebl-Komlos-Sos conjecture for trees of small bandwidth}}
\title[Trees of small bandwidth]{The Loebl--Koml\'os--S\'os conjecture for~trees~of~small~bandwidth}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
Let $G$ be a nonempty graph in which at least half the vertices have degree at least $k$.
We prove that $G$ contains every tree with $k$ edges and bandwidth at most
$\xi k$, for an absolute $\xi>0$ and all sufficiently large $k$.
This includes all $k$-edge trees of maximum degree at most $k^c$ for
some absolute $c>0$. For a sequence of $k$-edge trees $T$, bandwidth
$o(k)$ also characterizes when every $n$-vertex graph omitting $T$
can be split, by deleting $o(kn)$ edges uniformly in $n$, into components
with vertex covers of size at most $(1+o(1))k$. This bound is
asymptotically sharp.
\end{abstract}
\maketitle
\section{Introduction}

A nonempty graph of minimum degree $k$ contains every tree with $k$ edges.
Simply add the vertices one at a time, starting at a root and placing
each child after its parent. The Loebl--Koml\'os--S\'os conjecture asserts that
it suffices for half the vertices to have degree at least $k$
\cite[Conjecture~3.3]{Stein}. This condition still lets us add a leaf whenever its
parent has landed at a vertex of high degree. The difficulty is to send enough parents to these vertices at once.

The \emph{bandwidth} $\bw(T)$ is the least integer $w\ge0$ for which the vertices
of $T$ can be numbered consecutively so that the ends of every edge
differ by at most $w$. Graphs are finite and simple. Containment means
containment as a subgraph, with extra edges allowed.

\begin{theorem}\label{thm:exact}
There are constants $\xi>0$ and $k_0$ such that the following holds
for every $k\ge k_0$. If at least half the vertices of a nonempty
graph $G$ have degree at least $k$, then $G$ contains every $k$-edge
tree $T$ with $\bw(T)\le\xi k$.
\end{theorem}

\begin{corollary}\label{cor:degree}
There is a constant $c>0$ such that, for all sufficiently large $k$,
every nonempty graph with at least half its vertices of degree at least
$k$ contains all $k$-edge trees of maximum degree at most $k^c$.
\end{corollary}
\begin{proof}
For $k\ge2$ we have $\Delta(T)\ge2$ and $T$ has treewidth one, so by B\"ottcher, Pruessmann, Taraz and
W\"urfl \cite[Theorems~4 and~5]{BPTW},
\[
  \bw(T)\le\frac{6(k+1)\log\Delta(T)}{\log((k+1)/2)} .
\]
Take $c=\xi/12$ and apply Theorem~\ref{thm:exact}.
For an earlier bandwidth estimate for trees see Chung \cite[Theorem~3.9]{Chung}.
\end{proof}

The conjecture arose in the study of tree discrepancy. Erd\H{o}s,
F\"uredi, Loebl and S\'os \cite[Conjecture~2.3]{EFLS} record the
version of Koml\'os and S\'os with \emph{more} than half the vertices
of degree at least $k$. For paths, the trees of bandwidth one,
Bazgan, Li and Wo\'zniak \cite[Theorem~4]{BLW} proved the conjecture
for every $k$, including equality at half. Even for paths neither threshold can
be relaxed by a fixed proportion. Disjoint copies of $K_k$ rule out
degree $k-1$. For odd $k\ge3$, join a clique of order $(k-1)/2$ to
an independent set of order $(k+3)/2$ \cite[\S1]{KPR}. A fraction
$1/2-1/(k+1)$ of the vertices have degree $k$, but a path uses at
most one more independent vertex than clique vertices.

Hladk\'y and Piguet \cite[Theorem~1.5]{HP} and, independently, Cooley \cite{Cooley} proved the conjecture
for arbitrary trees when $k$ exceeds a fixed positive fraction of the
host order and that order is large. Hladk\'y, Koml\'os, Piguet,
Simonovits, Stein and Szemer\'edi \cite[Theorem~1.2]{HKPS}
proved an approximation for arbitrary host order. For each fixed $\alpha>0$ and all large $k$, it suffices for a proportion $1/2+\alpha$ of the vertices to have degree at least $(1+\alpha)(k+1)$. Theorem~\ref{thm:exact} keeps both thresholds exact
even when the order grows arbitrarily fast relative to $k$.

The Erd\H{o}s--S\'os theorem gives the same containment for all $k$-edge
trees under a different hypothesis, average degree greater than $k-1$.
The proof is due to GPT-6 Astra \cite{Astra}. Wood
\cite[Theorem~1]{Wood} gives an exposition, and Riordan and Scott
\cite{RS} give a simplification.
Neither degree condition implies the other. For $k\ge2$, a clique
of order $k+1$ together with $k+1$ isolated vertices meets the half
condition but has average degree $k/2$. A clique of order $3k$ with
$3k+1$ isolated vertices gives the reverse example.

Two announcements concern the Loebl--Koml\'os--S\'os conjecture directly.
F\"uredi and Simonovits \cite[Theorem~6.7]{FS} list the large-$k$
conjecture in full, referring to a planned proof. The corresponding
overview \cite[\S5]{HPS} describes that case as work in progress.
Pokrovskiy \cite[\S6, after Problem~6.11]{Pok} announced joint work with Versteegen and
Williams for large bounded-degree trees with linearly many leaves.
Our proof uses neither announcement.

\subsection{Which trees force a decomposition?}\label{sec:layers}
A vertex cover is a set meeting every edge. Pokrovskiy
\cite[Theorem~1.3]{Pok} showed that a graph avoiding a large tree of
bounded maximum degree can be split, at small cost, into components
with small vertex covers. He asked how far the degree restriction
can be relaxed. Pokrovskiy, Versteegen and Williams
\cite[\S9]{PVW} suggest considering sublinear maximum degree.
The following characterization explains the obstruction.

\begin{theorem}\label{thm:decomp}
Let $T$ range along a sequence of trees with $k$ edges, where $k\to\infty$.
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\bw(T)=o(k)$.
\item For each fixed integer $r\ge1$, the largest ball of radius $r$ in $T$
has order $o(k)$.
\item Uniformly over the choice of root, $V(T)$ admits an order in which
each parent precedes each of its children by at most $o(k)$ places.
\item Every $n$-vertex graph omitting $T$ can be made into a graph
whose components each have a vertex cover of size at most $3k$ by
deleting $o(kn)$ edges, uniformly in $n$.
\end{enumerate}
The equivalence holds even if we test \textup{(iv)} only on bipartite
graphs. When \textup{(i)} holds, the cover bound can be taken to be
$k+o(k)$ in general and $|Y_T|+o(k)$ for bipartite hosts, where $Y_T$
is a larger colour class of $T$. Both bounds are asymptotically sharp.
\end{theorem}

For bounded maximum degree Pokrovskiy proves the bound $(2+o(1))k$
in \cite[Theorem~5.2]{Pok} and improves it to $(1+o(1))k$
in \cite[Theorem~1.7]{Covers}. Proposition~\ref{prop:optimal}
extends the latter bound to the full class in Theorem~\ref{thm:decomp}.
In (iv) one may equivalently ask, for each fixed $\eps>0$ and all
large $k$, to delete at most $\eps e(G)$ edges whenever
$e(G)\ge\eps kn$. Indeed, use a budget of $\eps^2kn$ edges in one
direction. In the other, delete all edges of graphs with fewer than $\eps kn$ edges and use $e(G)\le kn$
for the rest, by minimum-degree peeling.

For example, give a root $m$ children and each child $m$ leaves. The
maximum degree is $m+1$ and $k=m^2+m$, yet one ball of radius two
contains the whole tree. This rules out sublinear degree as a sufficient
condition for (iv). These trees do satisfy the embedding conjecture by
Piguet and Stein's theorem for diameter at most five \cite[Theorem~2]{PS}.
Conversely, a star with $\lfloor\xi k/2\rfloor$ leaves and one arm
extended to bring the total to $k$ edges satisfies Theorem~\ref{thm:exact}
even with linear maximum degree. Simply list the centre, the short arms
and the long arm in order.

Write $d=k+1$. In a bandwidth order a ball of radius $r$ occupies
an interval of length at most $2r\bw(T)+1$. Thus (i) implies (ii).
The implication from small balls to ordinary bandwidth also follows from
the separator construction of \cite[Lemma~9]{BPTW}. We need the order
to respect a root.

\begin{lemma}\label{lem:order}
Under \textup{(ii)} every root admits a parent-first order of gap
$o(k)$, uniformly in the root. In any parent-first order of gap $w$,
vertices after a cut with an ancestor at most $r$ edges away before
the cut lie among the next $rw$ positions. This also holds in the
induced order of a subtree rooted at its vertex nearest the original root.
\end{lemma}
\begin{proof}
Give each edge an independent increment, equally likely to be $0$ or $1$.
The height of a vertex is the sum of the increments on its path from
the root. Order vertices by increasing height, breaking ties by
increasing depth. Each edge then spans at most two height classes.

Consider vertices at distance $j$ whose paths from their last common
ancestor have lengths $a,b$. Complementing the $b$ increments on the
second path shows that the heights agree with probability
$\binom{j}{b}2^{-j}=O(j^{-1/2})$ for $j>0$. Count nearby pairs
directly. For each fixed $R\ge1$, the expected number of ordered
equal-height pairs is at most
\[
 d\max_v |B_T(v,R)|+O(d^2/\sqrt R),
\]
where $B_T(v,R)$ is the ball about $v$ of radius $R$. Divide by $d^2$,
let $d$ tend to infinity using (ii), then let $R$ grow. The expectation
is $o(d^2)$, so some choice has largest height class $o(d)$.
The cut assertion follows by summing gaps along a path. Restriction
can only shorten them.
\end{proof}

Forgetting the root gives (i) from (iii).
\smallskip
\noindent\emph{A chain of layers.}
To deduce (ii) from (iv), suppose some ball of fixed radius
$R$ contains at least $\gamma k$ vertices infinitely often, for fixed
$\gamma>0$. Take $2\lceil 6k/b\rceil$ independent layers of order
$b=\lfloor\gamma k/(2R+2)\rfloor$ and put all edges between consecutive
layers only. This bipartite graph omits $T$, since a ball of radius
$R$ meets at most $2R+1$ layers.

Delete fewer than $b^2/16$ edges. In every consecutive pair more than
$3b/4$ vertices on each side still have degree greater than $3b/4$
across the pair. These vertices lie in one component, by common
neighbours on each side and an edge between the two sets. Successive
pairs share such vertices. Hence a single component contains more than
$9b^2/16$ edges of each pair. A cover needs more than $b/2$ vertices
per disjoint pair, hence more than $3k$ in all. This contradicts (iv)
since $b^2=\Omega_{\gamma,R}(kn)$.
Section~\ref{sec:decomp} proves (iii) implies (iv).

\subsection{From decomposition to containment}
Call $G$ a \emph{median host} if it is nonempty and at least half its
vertices have degree at least $k$. Write $H$ for the vertices of degree
at least $k$ and $O$ for the others, called high and ordinary vertices
respectively. For a vertex set $X$ put $d_X(v)=|N_G(v)\cap X|$.
For a subgraph $J$ of $G$, $d_J(v)$ counts only edges of $J$ incident
with $v$. Write $x_+=\max\{x,0\}$.

It suffices to exclude a sequence of median hosts missing trees of
bandwidth $o(k)$, since failure of Theorem~\ref{thm:exact}
would supply successively larger counterexamples of bandwidth at most
$k/i$ at step $i$. Decomposition loses edges, and a vertex of degree
exactly $k$ can cease to be high after a single loss. We retain the
original classification even in subgraphs. A parent mapped into $H$
can always receive a deferred leaf in $G$, since at most $k-1$ of
its neighbours are then occupied.

Write $\ell$ for the number of leaves of $T$, $K=\nu(T)$ for its
matching number and $D=d-2K$. A maximum matching can be chosen to
expose only leaves. From an exposed nonleaf follow an unmatched edge,
then the forced matching edge, and repeat without backtracking.
An exposed neighbour would give an augmenting path. Thus the path ends
at a matched leaf, and exchanging its edges moves the exposure to
that leaf. In particular $D\le\ell$. By K\H{o}nig's theorem a minimum
cover has size $K$. For $k\ge2$ we may take it to contain no leaf by
replacing any such leaf by its neighbour. It meets each matching edge
once and contains every leaf parent.

We apply the decomposition of Section~\ref{sec:decomp} in
Section~\ref{sec:local} to find a set of about $k$ vertices in which
at least $k/2-o(k)$ high vertices see almost the whole set.
When $D$ is a positive fraction of $k$, the cover has size
$K=(d-D)/2$, leaving room to spare among these high vertices.
We embed the tree without its leaves in this set and restore the
leaves in $G$ (Corollary~\ref{cor:deficiency}). This case illustrates
the method. The proof below splits according to the number of leaves.

The difficulty when $D=o(k)$ is that even a shortage of one place
can matter. With linearly many leaves, we use their parents to find
places outside the set. Sections~\ref{sec:robust} and~\ref{sec:many}
compare the degrees lost on removing such sets with the surplus of
high vertices in the remainder. With few leaves, we use paths of
degree-two vertices to move entire subtrees between sets. Moving
matched pairs frees places on both sides of the embedding
(Section~\ref{sec:few}).

Section~\ref{sec:conseq} applies the result to trees with few leaves
and to random trees. It also gives the precise degree growth for
which (iv) holds uniformly over all trees of maximum degree at most
$f(k)$, namely $f(k)=k^{o(1)}$.
\section{Small covers in graphs omitting the tree}\label{sec:decomp}

A family of edge-disjoint dense subgraphs can account for almost every
edge of \(G\) and still give very little information about its components.
Even a single common vertex can join two of the subgraphs. We follow
Pokrovskiy's method of grouping them into clumps \cite[Sections~3--5]{Pok}.
A large overlap permits a merger. If many small overlaps persist, we
shall use the shared vertices to pass from one clump to another while
embedding \(T\). Across a cut in the tree order we must then place the
first few generations of many branches at once. Lemma~\ref{lem:order}
bounds their \emph{total} size by \(o(d)\).

\begin{proposition}\label{prop:cover}
For every \(0<\eps<1\) there are \(\xi>0\) and \(d_0\) with the following
property. Let \(T\) be a rooted tree of order \(d\ge d_0\) with a
parent-first order of maximum parent--child gap at most \(\xi d\).
If an \(n\)-vertex graph \(G\) omits the underlying tree, one can
delete at most \(\eps dn\) edges so that each remaining component
has a vertex cover of size at most \((2+\eps)d\).
\end{proposition}

Fix \(\eps\). A failure of the proposition gives counterexamples with
\(d\to\infty\) and maximum gap \(w=o(d)\), by taking \(d_0=i\) and
\(\xi=1/i\). We work along this sequence, taking \(d\) sufficiently
large for each fixed choice of constants, independently of \(n\).
We use the given parent-first order throughout. In any descendant
subtree with the inherited root orientation the gaps are still at
most \(w\), so the first \(r\) generations beyond a prefix lie in
the next \(rw\) positions by summing gaps along ancestral paths.
We have \(e(G)\le dn\), since otherwise
successively removing vertices of degree less than \(d\) leaves a
nonempty subgraph of minimum degree at least \(d\), in which \(T\)
embeds greedily.

\subsection{Dense pieces and their covers}

Following Conlon, Fox and Sudakov \cite[Definition~2]{CFS}, we call a
graph \(p\)-cut-dense if every partition of its vertices into sets
\(X,Y\) has at least \(p|X||Y|\) crossing edges. Put
\[
 a=\eps/5,\qquad \lambda=a^2/64,\qquad
 0<p<a^2/1000,\qquad \beta=p\lambda/2 .
\]
Call a \(p\)-cut-dense subgraph of order between \(\lambda d\) and \(2d\)
an \emph{atom}. Its minimum degree is at least
\(p(\lambda d-1)\ge\beta d\). Fix a maximal family of edge-disjoint atoms.

\begin{lemma}
Fewer than \(adn\) edges lie outside the family.
\end{lemma}
\begin{proof}
Otherwise the uncovered edges contain a nonempty subgraph \(J\) of
minimum degree at least \(ad\), by the same deletion argument.
For any \(W\subseteq V(J)\) of size at most \(d\), fewer than \(ad/4\)
vertices have at least \(ad/2\) neighbours in \(W\). Indeed, adjoining
\(\lceil ad/4\rceil\) such vertices to \(W\) would give at least
\(a^2d^2/16\) edges on at most \(2d\) vertices, as each edge counts at
most twice. Split this graph repeatedly at cuts violating
\(p\)-cut-density, discarding the crossing edges. Each unordered pair
is separated at most once, so fewer than \(2pd^2\) edges are lost.
The remaining \(a^2d^2/32\) or more edges force a part of order at
least \(\lambda d\) by average degree, giving another atom.

Now embed \(T\) in order in \(J\). With \(W\) the occupied set, avoid
the exceptional vertices just counted at each choice. The root is free.
The image of a parent had fewer than \(ad/2\) occupied neighbours when
chosen and has lost at most \(w\) more choices since. Thus even after
the current exceptions are excluded a fresh neighbour remains. This
contradicts the absence of \(T\).
\end{proof}

We shall cover most edges by packing disjoint pairs of equal-sized
sets. Choose
\[
 \delta=\eps/10,\qquad
 0<\sigma<\min\{\beta\lambda/8,\eps\beta\lambda/30\},\qquad
 g=\sigma/4,\qquad 0<\tau<g\delta/100 .
\]
For a constant $\rho>0$ fixed by the next lemma, a \emph{pair} consists of disjoint shores of size \(L\ge\rho d\) in one atom,
with edge density at least \(g\) between any two subsets of the shores
of size at least \(\tau L\) each. Density is measured in that atom.
In particular, for any such subset of one shore, fewer than \(\tau L\)
vertices of the other have fewer neighbours in it than \(g\) times its size.

\begin{lemma}
There is a fixed \(\rho>0\) for which any subgraph of an atom with at
least \(\sigma d^2\) edges contains such a pair.
\end{lemma}
\begin{proof}
For a graph with \(m\le 2d\) vertices and \(e\ge\sigma d^2\) edges,
a random equal bipartition, omitting one random vertex if necessary,
has expected density \(2e/(m(m-1))\ge 2g\). Start with a partition
attaining at least this mean. Its shores have size at least
\(\sqrt{\sigma}d/3\). If two subsets violate the requirement, split
each shore at its subset. In the resulting four rectangles, the
deficient one has relative area at least \(\tau^2\) and density at
least \(g\) below the current mean. Some other rectangle has density
excess times relative area at least \(c=g\tau^2/3\). Thus each relative
side length and the density increment are at least \(c\). Trim the
longer side to the shorter by averaging, without decreasing density.
At most \(\lceil1/c\rceil\) increments are possible, so we may take
\(\rho=(\sqrt{\sigma}/4)c^{\lceil1/c\rceil}\).
\end{proof}

Partition the atoms into groups. A \emph{clump} \(P\) is the union of the
atoms of a group, with just their edges. In \(P\) take a family of
vertex-disjoint pairs of \emph{maximum cardinality} \(t=t(P)\), each
supported by a single constituent atom. Every atom has at least
\(\lambda\beta d^2/2\) edges, so \(t\ge1\). Let \(M=M_P\) be the
union of the shores. Every constituent atom \(F\) satisfies
\begin{equation}\label{eq:atom-contact}
 e(F-M)<\sigma d^2,\qquad |V(F)\cap M|\ge\beta d/2 .
\end{equation}
The first inequality follows since otherwise another pair could be
added. If the second failed, at least \(\lambda d/2\) vertices outside
\(M\) would each have at least \(\beta d/2\) neighbours there in \(F\),
contrary to the first.

Let \(B_P\) consist of \(M\) and all other vertices with at least
\(\beta d/2\) neighbours in \(M\) in \(P\). On \(B_P\) consider all
edges of \(P\) meeting \(M\), including those internal to \(M\).
This costs fewer than \(3\sigma d^2\) omitted edges per atom. Indeed,
besides the edges of \(F-M\), we lose only edges into \(M\) from
vertices of \(F\) outside \(B_P\). Each such vertex has at least
\(\beta d/2\) neighbours in \(F-M\), so there are fewer than
\(4\sigma d/\beta\) of them, each losing fewer than \(\beta d/2\) edges.
We defer all deletions until the end, keeping the full clumps available
for embedding.

\subsection{Merging clumps}

We need a small cut-dense subgraph through which we can reach every
pair. Fix \(0<\kappa<1\), to be specified later. For each clump \(P\)
we maintain a set \(C_P\) and a list of constituent atoms contained in
\(C_P\) whose union covers \(M_P\). Put \(S_P=C_P\cup B_P\). Start
with one clump per atom, using its whole vertex set for \(C_P\) and
the atom itself for the list. Merge two clumps whenever
\[
 |S_{P_1}\cap S_{P_2}|\ge\kappa d .
\]
The roles of the three sets are different. The shores $M_P$ cover
the retained edges on $B_P$. We use $C_P$ to travel between pairs,
and $S_P$ to detect overlaps involving either set.

\begin{lemma}\label{lem:clump-bounds}
For clumps of index \(t=t(P)\) we can keep \(|C_P|\le A_t d\) and
at most \(A_t\) atoms on the list, with \(A_t\) independent of
\(\kappa\). For each \(x\in S_P\) some listed atom \(F\) satisfies
\(|N_P(x)\cap V(F)|\ge\beta d/(2A_t)\). The witness \(F\) need
not contain \(x\). Also \(P[C_P]\) is \(q_t\)-cut-dense for some
\(q_t>0\) which may depend on \(\kappa\).
\end{lemma}
\begin{proof}
We use two facts about cut-dense graphs of order \(\Theta(d)\), with
fixed positive cut-density. Adjoining \(O(d)\) vertices each with
\(\Omega(d)\) neighbours in the graph preserves a positive cut-density.
So does taking the union of two such graphs overlapping in \(\Omega(d)\)
vertices. Indeed, if the ratio of crossing edges to the product of
the part sizes tended to zero, both sides would have order \(\Omega(d)\)
by the minimum degree. Each original graph would lie on one side up
to \(o(d)\) vertices, since only \(o(d^2)\) edges cross. In the first
case the added vertices on the other side would send \(\Omega(d^2)\)
edges across. In the second the overlap would put both graphs on the
same side up to \(o(d)\) vertices.

At a merger write \(t_i=t(P_i)\). The new index satisfies
\(\max(t_1,t_2)\le t\le t_1+t_2\), by assigning each pair to its
supporting atom. If \(t=t_i\), keep the old family, set and list from
\(P_i\). Any vertex newly in \(S_P\) has at least \(\beta d/2\)
neighbours in the retained \(M_{P_i}\), so dividing these neighbours
among the listed atoms suffices.

If \(t>\max(t_1,t_2)\), choose a new maximum family and add one
supporting atom per pair to the combined lists. Take \(C_P\) to be
the union of both old sets \(C_{P_i}\), the vertices of the new
supporting atoms and a set \(I\) of \(\lceil\kappa d\rceil\) vertices
of the overlap. Each \(x\in I\setminus C_{P_i}\) has at least
\(\beta d/2\) neighbours in \(M_{P_i}\). Enlarge both old sets by
\(I\) and join them using the two facts above. Each new supporting
atom from \(P_i\) meets the \emph{old} \(M_{P_i}\) in at least
\(\beta d/2\) vertices by \eqref{eq:atom-contact}, so the union rule
applies again. Thus only a strict increase in the index calls for a
weaker cut-density bound. For fixed \(t\) each increase requires only
a bounded number of these operations.

The bounds on order and list length follow with \(A_1=4\) and
\(A_t=2A_{t-1}+2t+4\) for \(t>1\). Old neighbour bounds persist,
vertices in a new atom use its minimum degree, and vertices added
through \(I\) or \(B_P\) can divide their contacts with an old or
new \(M\) among the listed atoms. This also proves the neighbour
bound for vertices of \(S_P\) outside \(C_P\).
\end{proof}

Stop provisionally at the first \(|M_P|>(2+\eps)d\). This cannot
occur initially. Before this merger \(2\rho dt\le(2+\eps)d\).
Since a new index is at most the sum of its predecessors, we have
\(t\le t_*=\lceil3/\rho\rceil\) up to and including the merger.
We may therefore fix
\[
 A=A_{t_*},\qquad h=\beta/(2A)
\]
before choosing \(\kappa\). We use the next lemma twice. Inside
\(P[C_P]\) its constants may depend on \(\kappa\). To separate the
final clumps we apply it inside the original atoms, so the constants
needed to choose \(\kappa\) are independent of it.

\begin{lemma}\label{lem:rank}
Let \(J\) be \(q\)-cut-dense of order between \(c_0d\) and \(C_0d\),
and let \(U\subseteq V(J)\) have size at least \(u_0d\), with all
four constants positive and fixed. There are constants \(R\) and
\(b>0\) depending only on these parameters and ranks \(0,\ldots,R\)
on \(V(J)\) such that \(U\) is the set of rank zero and every vertex
of positive rank has at least \(bd\) neighbours of smaller rank.
\end{lemma}
\begin{proof}
Start with \(U\) and in each round add all vertices with at least
\(bd\) neighbours already reached, where \(b<\min(qu_0/2,qc_0/4)\).
For the reached set \(W\), at least a \(q/2\) fraction of the remaining
vertices have at least \(q|W|/2\) neighbours in \(W\), by averaging.
In boundedly many rounds fewer than \(qc_0d/4\) remain, and the minimum
degree brings them all in. Use the round of arrival as rank.
\end{proof}

\subsection{Embedding across the pairs}

\begin{lemma}
For every fixed \(\kappa\), no clump reaches \(|M_P|>(2+\eps)d\).
\end{lemma}
\begin{proof}
At a first violation let the pairs have shore sizes \(L_i\).
Since \(\sum_i L_i>(1+\eps/2)d\) and
\((1-\delta)(1+\eps/2)>1\), divide the order of \(T\) into
consecutive intervals, using each pair at most once, with at most
\(\lfloor(1-\delta)L_i\rfloor\) vertices in interval \(i\).
Rounding costs at most \(t_*\). Even if all vertices of an interval
use the same shore, a linear margin remains.

In pair \(i\) omit vertices with fewer than \(gL_i\) neighbours on
the opposite shore, fewer than \(\tau L_i\) on each side. The
remaining set \(U_i\) has minimum degree across the pair at least
\((g-\tau)L_i\). Apply Lemma~\ref{lem:rank} in \(P[C_P]\) with
each \(U_i\) in turn, taking common bounds \(R,b\).
There is a single reserve \(Z\subseteq C_P\) with
\[
 |Z|\le \min(g,\delta)\rho d/8
\]
such that for every \(i\) each vertex of positive rank for \(i\) has
at least \(b'd\) neighbours in \(Z\) of smaller rank for \(i\).
Indeed, sample independently with fixed probability \(s>0\) so small
that \(2sA\le\min(g,\delta)\rho/8\). Chernoff bounds for the size
and the \(O(d)\) neighbour tests give the assertion with \(b'=sb/2\).

Embed in order, always using fresh vertices. In interval \(i\) start
the tree root, if present, in \(U_i\setminus Z\). For a parent in
an earlier interval or placed in \(Z\) in this interval, use its
rank for \(i\). At positive rank send the child to a neighbour of
smaller rank in \(Z\). At rank zero send it across the pair into
\(U_i\setminus Z\). Once inside the pair outside \(Z\), continue
across the pair outside \(Z\) for the rest of this branch in the
interval, using the full shores. At the next interval we start again
with the ranks for its own pair, even if a branch is still in \(Z\).

By Lemma~\ref{lem:order}, at most \(Rw\) vertices of this interval use
\(Z\), so only \(o(d)\) are used there altogether. Each first step
from rank zero into \(U_i\setminus Z\) occurs within the first
\((R+1)w\) positions of the interval. Earlier intervals used disjoint
pairs outside \(Z\), so this step has at least
\((g-\tau)L_i-|Z|-(R+1)w\) choices.

At every placement in the pair outside \(Z\), including the root and
each first step, require adjacency to at least a \(g\) fraction of the
currently free vertices outside \(Z\) on the opposite shore. Each shore
has at least
\(\delta L_i-|Z|\ge\delta L_i/2\) free vertices outside \(Z\), so
this excludes fewer than \(\tau L_i\) candidates on a given shore.
The initial choices above suffice. Thereafter an internal parent has
at least \(g\delta L_i/2-w>\tau L_i\) choices left for each child
in this interval. This completes an embedding, a contradiction.
\end{proof}

\subsection{Separating the clumps}

The mergers terminate, and distinct final clumps satisfy
\(|S_P\cap S_{P'}|<\kappa d\). A single clump might still share
most of its vertices with the union of many others. We need to
control this total overlap in one direction.

\begin{lemma}\label{lem:clump-order}
Put \(\alpha=\eps\beta/20\). For sufficiently small fixed \(\kappa>0\)
the final clumps can be ordered so that
\[
 \left|S_P\cap\bigcup_{P'\text{ later}} S_{P'}\right|\le\alpha d
 \qquad\text{for every }P.
\]
\end{lemma}
\begin{proof}
Remove clumps successively whenever at most \(\alpha d\) vertices
of their set \(S_P\) occur in the other remaining sets. Suppose
this stops with \(z>0\) clumps. We shall embed \(T\) using the
vertices shared by these sets to move between clumps.

\smallskip
\noindent\textit{Finding enough shared vertices.}
Use the listed atoms of each remaining clump as rows of an incidence
matrix and the shared vertices as columns. For each \(x\) shared by
\(S_P\) with another set, enter a single incidence in column \(x\)
for \(P\), in a row \(F\) with \(|N_P(x)\cap V(F)|\ge hd\) given by
Lemma~\ref{lem:clump-bounds}. There are more than \(z\alpha d\)
incidences. Each column has at least two, all in distinct clumps.

Repeatedly delete rows of degree less than \(ud\), where
\(u=\alpha/(4A)\), and columns of degree less than two. Row deletions
cost at most \(Azu d\) incidences. Charge the last incidence lost
when deleting a column of degree one to an earlier row deletion in
that same column. These charges are distinct, so at most
\(2Azu d<z\alpha d\) incidences disappear. Some survive. For every
surviving incidence \((F,x)\), specify another surviving row at \(x\)
as its destination. A subtree passed to that row has its root at
\(x\), possibly outside the destination atom. Edges of the destination
clump give \(x\) at least \(hd\) neighbours in that atom.

In each row \(F\) of \(P\) select \(\lceil ud\rceil\) incident
vertices for outgoing moves. Incoming moves may still use any surviving
incidence. At least \(vd\) vertices of \(F\) have at least \(vd\)
neighbours among its selected vertices by edges of \(P\), where
\(v=hu/10\). Indeed, there are at least \(hu d^2\) ordered adjacencies
between these sets. If fewer vertices qualified, there would be at most
\(4vd^2\), since each set has size at most \(2d\). This count allows
the sets to overlap.

Apply Lemma~\ref{lem:rank} in each original atom \(F\) with the
qualifying vertices as the set of rank zero. The resulting \(b_0,R_0\)
depend only on \(p,\lambda,v\), independently of \(\kappa\). We can
now specify the constants in order. Put
\[
 m=\min(v,b_0,h,\beta),\qquad
 0<\zeta<m/100,\qquad s_0=\lfloor\zeta d\rfloor,\qquad
 J=\lceil 2/\zeta\rceil .
\]
Choose \(\kappa>0\) so small that
\[
 (2J+16/h+2)\kappa<m/100,\qquad 4\kappa/h<h/100 .
\]

\smallskip
\noindent\textit{Assigning subtrees.}
A rooted descendant subtree is large if its order exceeds \(s_0\).
Assign \(T\) to any surviving row. Whenever we assign a large subtree
to a row, mark its clump immediately and queue the subtree. In one
step we process a whole queued subtree by embedding its first \(s_0\)
vertices and continuing a bounded number of generations until we
pass the remaining branches to other rows. Each branch so assigned
already has its root placed at a shared vertex. For a small subtree
defer all further placements and charge its full order to its
destination clump. Call a clump saturated when its small subtrees
have total charge at least \(hd/16\). At every move exclude marked
and saturated destinations.

Thus a clump receives at most one large subtree and at most
\(hd/16+s_0\le hd/8\) vertices in small subtrees. It may receive
small subtrees before a large one. At most \(16/h\) clumps are
saturated since the small subtrees are disjoint. At most \(J\)
clumps are marked since the prefixes of length \(s_0\) are disjoint,
including the future prefixes of queued subtrees. Indeed, each
successor subtree lies entirely beyond its predecessor's prefix.

\smallskip
\noindent\textit{Processing a large subtree.}
Let its row be \(F\) in \(P\). In the restricted order embed the
first \(s_0\) vertices greedily in \(F\), keeping the assigned root
if present. This root may be outside \(F\), but has \(hd\) or more
neighbours in it by edges of \(P\), and all its children occur in
the prefix since \(1+w\le s_0\). Other parents use the minimum
degree \(\beta d\) in \(F\). Each earlier step took place in the
set \(S_{P'}\) of a different marked clump, including the placement
of every root passed to another row. Hence at most \(J\kappa d\)
vertices in \(S_P\) are already occupied when this step starts.

Continue in the restricted order, skipping proper descendants of
roots passed to other rows. If the parent has positive rank, place
the child at a fresh neighbour of smaller rank in \(F\). At rank
zero choose a fresh neighbour among the selected shared vertices of
this row with an allowed destination. Place the child there and
assign its subtree to that destination, marking or charging as above.

All new images belong to \(S_P\). Beyond the prefix at most
\((R_0+1)w=o(d)\) vertices are placed, including the roots passed on,
by Lemma~\ref{lem:order} applied before skipping descendants. Thus
the whole step uses at most \(2s_0\) vertices. Each rank decrease
has at least \(b_0d\) candidates and each move to another row at least
\(vd\) before exclusions. Each forbidden destination clump rules out
fewer than \(\kappa d\) candidates by the overlap bound. Together
with occupied vertices the exclusions cost at most
\((2J+16/h)\kappa d+2s_0<md\). This justifies every choice, including
the greedy prefix. When the queue empties only the deferred subtrees
remain, with distinct roots already placed.

\smallskip
\noindent\textit{Completing the small subtrees.}
For any clump \(P\) receiving a small subtree, at most
\(2s_0+J\kappa d\) vertices of \(S_P\) have been used so far. Only
the possible large step in \(P\) could have used more than \(\kappa d\)
there. Complete each small subtree in parent-first order inside its
assigned atom, choosing uniformly among fresh neighbours there.
The root has at least \(hd\) neighbours there in its clump, and later
parents have at least \(\beta d\) in the atom.

Stop as soon as, for any such \(P\), placements in other clumps
during this completion have used at least \(hd/4\) vertices of \(S_P\).
Before stopping, each choice has at least
\[
 hd-(2s_0+J\kappa d)-hd/8-hd/4\ \ge\ hd/2
\]
candidates, allowing for all small subtrees in its own clump.
Fix \(P\). At any step in a different clump, conditionally on the
past, the probability of hitting \(S_P\) is at most
\(\kappa d/(hd/2)=2\kappa/h\). Let \(X_P\) count such hits, including
any stopping step, counting zero for steps in \(P\) and padding with
zeros to \(d\) steps after stopping or completion. Iterating conditional
expectations gives
\[
 \mathbb E\exp(X_P)\le
 \bigl(1+(e-1)2\kappa/h\bigr)^d,\qquad
 \Pr(X_P\ge hd/4)\le \exp(-hd/5).
\]
The large steps fixed the destination clumps before the random choices.
There are at most \(d\) such clumps, regardless of \(n\), since the
small subtrees are disjoint. A union bound over just these clumps
shows that with positive probability we never stop. This embeds
\(T\), proving the lemma.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:cover}]
In the order just obtained, retain from \(P\) all edges meeting
\(M_P\) with both ends in
\(B_P\setminus\bigcup_{P'\text{ later}} S_{P'}\).
These vertex sets are disjoint, and the restriction of \(M_P\)
covers every resulting component from \(P\). The extra loss at
shared vertices is at most
\(\alpha d|B_P|\le 2\alpha e(P)/\beta\), since every vertex of
\(P\) belongs to an atom. Each atom has at least
\(\lambda\beta d^2/2\) edges, so the total cost is at most
\[
 adn+\left(\frac{6\sigma}{\lambda\beta}+
             \frac{2\alpha}{\beta}\right)e(G)<\eps dn .
\]
Each of the constructed covers has size at most \((2+\eps)d\),
a contradiction.
\end{proof}

Under \textup{(iii)} of Theorem~\ref{thm:decomp} we have \(w=o(d)\).
Applying the proposition for arbitrarily small fixed \(\eps\) and using
\(d=k+1\) gives \textup{(iv)} with the stronger cover bound
\((2+o(1))k\), uniformly in the host order.
\section{Localizing the high vertices}\label{sec:local}

Deleting even one edge at every high vertex may destroy the median
condition. We keep track of which vertices were high in $G$ and ask
where their surviving edges go. First we find a set of order close to
$k$ with few edges leaving it in the retained graph. A count over all
components will then give many disjoint sets of this kind.

Throughout this section $k\to\infty$, $\bw(T)=o(k)$ and we use the order
of Lemma~\ref{lem:order}, with parent--child gap $w=o(k)$. Write
$X_T,Y_T$ for the colour classes of $T$, with $|X_T|=a\le |Y_T|$.

\subsection{Using a matching of regular pairs}

Besomi, Pavez-Sign\'e and Stein \cite[\S5]{BPS} distinguish bipartite
and nonbipartite components of the reduced graph when embedding
bounded-degree trees. We use Pokrovskiy's two-copy construction
\cite[Lemmas~3.6--3.7, 5.4--5.5]{Covers}, in which a cluster can
serve once for each colour of the tree. We distribute consecutive intervals over
oriented edges and use short walks to join the intervals.
Recall that a pair is $\eps$-regular if restricting each side to
more than an $\eps$ fraction of its vertices changes the edge density
by less than $\eps$.

\begin{lemma}\label{lem:match}
Let $T$ be a $k$-edge tree with $\bw(T)=o(k)$ and larger colour class
$Y_T$ (either class in a tie). Fix a subgraph $G_0$ of $G$.
Let $F$ be a connected graph on at most
$N$ disjoint clusters of size $s\ge ck$ in $G_0$, each edge representing
an $\eps$-regular pair of density at least $p$ in $G_0$.
Here $N,c,p$ are fixed, $c,p>0$, $0<\gamma<1$
is fixed and $0<\eps<\gamma p/200$. Suppose we have $m$ oriented edges
of $F$, each cluster occurring at most once as a tail and at most once
as a head. Both orientations of an edge may occur. Then $G_0$ contains
$T$ for large $k$ if either
\begin{enumerate}[label=(\roman*)]
\item $F$ is nonbipartite and $ms\ge(1+\gamma)k$, or
\item $F$ is bipartite, all tails are in the same part and
      $ms\ge |Y_T|+\gamma k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Cut the order into $J$ consecutive intervals of sizes differing by at
most one. Independently choose a uniform listed edge for each interval,
planning to send $X_T$ to its tail and $Y_T$ to its head.
The expected load of a cluster is at most $d/m$ in (i) and $|Y_T|/m$
in (ii). Both bounds are at most $(1-\gamma/3)s$ for large $k$, since
$|Y_T|\le k$. The variance is at most $J\lceil d/J\rceil^2$.
Taking $J$ sufficiently large in terms of $c,N,\gamma$, Chebyshev's
inequality and a union bound give a plan with every load at most
$(1-\gamma/4)s$.

Keep the plan on the first interval. In each later interval, for each
earlier parent with children in it, take a walk from its assigned
cluster to the planned tail. Require the alternating colours along
the walk to start at the parent's colour and end at $X_T$. In (i)
the graph on states (cluster, colour), with steps along edges changing
colour, is connected because $F$ has an odd cycle. In (ii) the two
parts already prescribe the colours. Thus a walk of length at most
$2N$ exists, possibly of length zero. Continue it by alternating along
the planned edge. For all children entering from this parent and their
descendants still in the interval, use the same walk indexed by distance
from the parent. Each component induced by a later interval has a
unique entering edge, at its vertex nearest the root. This defines
a homomorphism to $F$.

By Lemma~\ref{lem:order}, changes occur only in the first $2Nw$ positions
of each interval. Thus at most $2NJw=o(k)$ assignments change and every
load is at most $(1-\gamma/5)s$. Each parent needs at most two clusters
for its children. Indeed $w<\lfloor d/J\rfloor$, and all its children
in a given interval have the same assignment.

Embed in order, testing all neighbourhoods in $G_0$.
On placing a vertex require it to see at least a
$(p-\eps)$ fraction of the currently unused vertices in each of its
child clusters. Each unused set has size at least $\gamma s/5$, so
regularity excludes at most $2\eps s$ choices in total. The root has
$s$ initial choices. For every other vertex its parent still offers
at least $(p-\eps)\gamma s/5-w>2\eps s$ choices, since at most $w$
positions have elapsed.
\end{proof}

\subsection{A set of order close to \texorpdfstring{$k$}{k}}

Suppose henceforth that $G$ omits $T$. The class $Y_T$ has at most
$a-1$ nonleaves, since its degree sum is $k=|Y_T|+a-1$.
Consequently a bipartite subgraph of minimum degree greater than
$\lfloor k/2\rfloor$ with one part in $H$ would suffice. Place $X_T$
on that side and omit the leaves in $Y_T$. Each remaining colour
has at most $a\le\lfloor(k+1)/2\rfloor$ vertices, so we can embed
greedily across the parts and restore the omitted leaves in $G$.

\begin{lemma}\label{lem:peel}
A subgraph of $G$ with a vertex cover of size at most $3k$ has fewer
than $13k$ vertices in $H$ of subgraph degree at least $0.9k$.
\end{lemma}
\begin{proof}
Otherwise choose $10k$ such vertices outside the cover. They send
at least $9k^2$ edges to the cover. In this bipartite graph repeatedly
remove a vertex of current degree at most $\lfloor k/2\rfloor$.
At most $13k\lfloor k/2\rfloor<9k^2$ edges can disappear, so the
preceding embedding applies.
\end{proof}

\begin{lemma}\label{lem:local}
Suppose $G$ omits $T$. Let $J$ be a subgraph of $G$ on $R$, where
$bk\le |R|\le Mk$ for fixed $0<b\le M$.
Assume that $Z\subseteq H\cap R$ contains every vertex
of $J$-degree at least $k$, that $|Z|\ge |R|/2-o(k)$ and that
$d_J(z)\ge k-o(k)$ uniformly on $Z$. There is a set $Q\subseteq R$
with
\[
 |Q|=k+o(k),\qquad |Q\cap Z|\ge k/2-o(k),\qquad
 e_J(Q,R\setminus Q)=o(k^2).
\]
\end{lemma}

\begin{proof}
First $a\ge a_0 k$ for some fixed $a_0>0$. Otherwise take a subsequence
with $a=o(k)$. If $J[Z]$ has $\Omega(k^2)$ edges along a further
subsequence, peeling vertices of small degree leaves minimum degree
$\Omega(k)$. Embed the at most $2a-1$ nonleaves there and restore all
leaves. Hence $e(J[Z])=o(k^2)$. The sum over $Z$ of positive shortfalls
of crossing degree from $k$ is then $o(k^2)$. The same holds across
the cut on $R\setminus Z$, since each such degree is below $k$,
$|R\setminus Z|\le |Z|+o(k)$ and the cut has at least $k|Z|-o(k^2)$
edges. Removing the $o(k)$ vertices with shortfall above $k/8$ leaves
minimum crossing degree at least $3k/4$, again impossible.

Apply Szemer\'edi's regularity lemma \cite[Theorem~5.11 of v5]{HP} to $J$
with precision $\eps$ and at least $\lceil 1/\eps\rceil$ clusters,
taking the nonempty sets among $Z$ and $R\setminus Z$ as the initial
partition. Thus every nonexceptional cluster lies wholly in one part.
Retain only regular pairs of density at least $p$, deleting
also edges within clusters and those meeting the exceptional set.
For fixed parameters the number of clusters is bounded and their
common size $s$ is at least $ck$ for some $c>0$. The remaining graph
$J'$ satisfies
\begin{equation}\label{par:reg}
 \sum_{v\in R}\bigl(d_J(v)-d_{J'}(v)\bigr)=O_M((p+\eps)k^2).
\end{equation}
Indeed each of the exceptional set, within-cluster edges and irregular
pairs costs $O(\eps|R|^2)$ incidences, and sparse pairs cost at most
$p|R|^2$.

We use successive fixed choices $\gamma,p\downarrow0$ and
$0<\eps<\min\{p^2,\gamma p/200\}$. For each choice take $k$ large
enough for the input errors to be negligible compared with $p$, and
for Lemma~\ref{lem:match} in $G_0=J'$ with the resulting cluster bounds. Passing
to the next choice only beyond these thresholds permits $o(1)$ errors
below.

Mark the clusters in $Z$ losing at most $\sqrt p\,k$ incidences per
vertex on average. By \eqref{par:reg} they contain all but $o(k)$
vertices of $Z$. We measure sizes here in vertices, identifying a
cluster set with its union. A cluster has measure $s$ and a matching
of $m$ edges has measure $ms$. Section~\ref{sec:robust} divides these
measures by $k$. The neighbours of each marked
cluster in the reduced graph of retained pairs have measure at least
$k-o(k)$, by averaging the retained degrees. Take a component $F$
maximizing the fraction marked. This fraction is at least $1/2-o(1)$,
so $|F|\ge k-o(k)$.

If $F$ is bipartite, each part has measure at least $k-o(k)$. This
follows from the degree bound when both parts have marks. If all
marks lie on one side, the other side has measure at least $k-o(k)$
and the fraction marked gives the bound on the first side as well.
A vertex cover either contains all marks or contains the neighbourhood
of a missed mark. Thus its measure is at least $k-o(k)$.
By K\H{o}nig's theorem a matching of this measure exists.
Orienting it consistently contradicts Lemma~\ref{lem:match}(ii),
since $|Y_T|\le k+1-a_0k$.

Otherwise form the bipartite double cover of $F$ with both orientations
of every edge from the left copy to the right. A matching of measure
$(1+\gamma)k$ or more would give Lemma~\ref{lem:match}(i).
By K\H{o}nig's theorem there is a vertex cover of measure at most
$k+o(k)$. Group the original clusters into $A,B,C$ according as two,
one or zero copies are selected. Then
\[
 2|A|+|B|\le k+o(k),\qquad N_F(C)\subseteq A.
\]
In particular $C$ has no mark. If $B$ has a mark then
$|A|+|B|\ge k-o(k)$, whence $|A|=o(k)$. Take $Q=A\cup B$.
Only $A$ can send retained edges out of $Q$. If $B$ has no mark, all
marks lie in $A$, so the fraction marked gives $|F|\le k+o(k)$.
Take $Q=F$. Both choices include all marks of $F$, and restoring the
edges discarded in \eqref{par:reg} adds only $o(k^2)$ to the cut.
\end{proof}

The boundary of $Q$ is small in $J$ and may be large in $G$.
For the following estimate we count vertices missed in $G$, including
the vertex itself. Lemma~\ref{lem:local} gives
\begin{equation}\label{eq:localholes}
 \sum_{z\in Z\cap Q}|Q\setminus N_G(z)|
 \le |Z\cap Q|\bigl(|Q|-k+o(k)\bigr)+e_J(Q,R\setminus Q)=o(k^2).
\end{equation}
This gives a short route to the median theorem when a maximum matching
of the tree leaves many vertices exposed.

\begin{corollary}\label{cor:deficiency}
For fixed $\delta>0$, every median host contains $T$ for large $k$
along any sequence with $\bw(T)=o(k)$ and $D=d-2K\ge\delta k$.
\end{corollary}
\begin{proof}
Suppose otherwise. Use Theorem~\ref{thm:decomp} to delete $o(kn)$
edges so each component has a vertex cover of size at most $3k$.
Designate the high vertices retaining degree at least $(1-\tau)k$.
Choosing $\tau\downarrow0$ slowly, all but $o(n)$ high vertices
qualify, since each failure costs at least $\tau k$ deleted incidences.
In a component maximizing the designated fraction, that fraction is
at least $1/2-o(1)$. Its order lies between $k-o(k)$ and $40k$ by the
degree bound and Lemma~\ref{lem:peel}.

Apply Lemma~\ref{lem:local} with the designated set $Z$. By
\eqref{eq:localholes}, choose $A\subseteq Z\cap Q$ of size $k/2+o(k)$
with each vertex missing $o(k)$ in $Q$. From $Q\setminus A$ discard
$o(k)$ vertices so that every remaining vertex misses $o(k)$ in $A$,
and call the remainder $B$. Both steps use averaging. Here $B$ may
also contain high vertices.

Delete all leaves of $T$. Send a minimum cover of the original tree
avoiding leaves to $A$ and the other remaining vertices to $B$.
The two demands are $K$ and $d-\ell-K\le K$, since $\ell\ge D$.
As $K\le(d-\delta k)/2$, each side has linear slack. Greedy placement
in parent-first order succeeds since no edge is required inside $B$.
Every deleted leaf has its neighbour in the cover, so all can be
restored in $G$.
\end{proof}

\subsection{Counting over the components}

To handle smaller matching deficiency we need to locate almost all
vertices. A \emph{block of tolerance $\theta$} is a pair of disjoint
sets $A\subseteq H$, $B\subseteq O$, each of size $k/2\pm\theta k$,
such that each vertex of $A$ misses at most $\theta k$ in $A\cup B$
and each vertex of $B$ misses at most $\theta k$ in $A$.
We require $B$ to consist of ordinary vertices because the later
median count gives the two sides opposite signs.

The obstacle to iterating Lemma~\ref{lem:local} is that removing $Q$
might leave too few designated vertices. Consider a family of disjoint
sets $Q_i$ of order $k+o(k)$, each containing at least
$(1/2+\alpha)k$ high vertices that each miss $o(k)$ in $Q_i$, for
fixed $0<\alpha<1/2$. All errors in families are uniform. We call
these \emph{surplus sets}. Choose $A_i$ from the indicated vertices.
As above, remove $o(k)$ vertices of $Q_i\setminus A_i$ by averaging,
and trim this side further if necessary to bring the total down to
at most $d$. Writing $B_i$ for the remaining side and reusing $Q_i$
for $A_i\cup B_i$, we obtain, with a common integer $e=o(k)$,
\begin{equation}\label{eq:surplustrim}
 \begin{gathered}
 |A_i|=\lfloor(1/2+\alpha/2)k\rfloor,\qquad
 0\le d_i=d-|Q_i|=o(k),\\
 |Q_i\setminus N_G(x)|\le e\quad(x\in A_i),\qquad
 |A_i\setminus N_G(y)|\le e\quad(y\in B_i).
 \end{gathered}
\end{equation}
Here $B_i$ may contain high vertices. Every $x\in A_i$ has at least
$k-(|Q_i|-1)=d_i$ neighbours outside $Q_i$.

If $\ell\ge\delta k$ for fixed $\delta>0$, even one such set suffices
to embed $T$. Delete $d_i+2(e+1)$ original leaves. Prescribe a minimum
cover avoiding leaves for $A_i$ and distribute the other remaining
vertices so that each side has $e+1$ unused places. This is possible
since $K\le d/2\le |A_i|-e-1$. No edge is required inside $B_i$,
so greedy placement followed by leaf restoration works as before.
For fewer leaves it will suffice to rule out large families.

\begin{lemma}\label{lem:extract}
Suppose $\bw(T)=o(k)$ and $G$ omits $T$.
Let $X\subseteq V(G)$ be nonempty, $m=|X|$
and $F=X\cap H$. Assume
\[
 |F|\ge m/2-o(m),\qquad
 \sum_{v\in F}(k-d_{G[X]}(v))_+=o(km).
\]
Suppose that, for every fixed $0<\alpha<1/2$ and $\mu>0$, no subsequence admits
a family of at least $\mu m/k$ disjoint surplus sets in $X$ with
parameter $\alpha$. This holds in particular if $\ell\ge\delta k$
for fixed $\delta>0$. Then disjoint blocks of tolerance $o(1)$ in
$X$ cover all but $o(m)$ vertices of $X$.
\end{lemma}

\begin{proof}
Apply Theorem~\ref{thm:decomp} inside $G[X]$, obtaining components
with covers of size at most $3k$. The total shortfall on $F$ is still
$o(km)$, charging both ends of each deleted edge. As in
Corollary~\ref{cor:deficiency}, designate a set $Z\subseteq F$ with
$|F\setminus Z|=o(m)$ by a threshold $(1-o(1))k$ on retained degree.
This includes every vertex of retained degree at least $k$.
Components meeting $Z$ have order at least $k-o(k)$, so there are
at most $2m/k$ of them. Each contains fewer than $13k$ designated
vertices by Lemma~\ref{lem:peel}.

\emph{Extraction in parallel.}
Consider any collection of these components of order at most $40k$
with at least half their vertices designated up to a uniform $o(k)$
error. In one round apply Lemma~\ref{lem:local} to each, taking one
set $Q$ per component. Its conclusions and \eqref{eq:localholes}
hold uniformly, since otherwise a sequence of offending components
would contradict the lemma.

For any fixed $0<\rho<1/2$, only $o(m/k)$ of the chosen sets can have
more than $k/2+\rho k$ designations. Otherwise \eqref{eq:localholes}
would give a forbidden family with parameter $\rho/2$ after ignoring
$o(k)$ exceptional rows in each set. Thus we can take $\rho\downarrow0$
slowly and discard the components exceeding this threshold at total
cost $o(m)$ vertices. In each other component record $Q$ and remove
it. Bound all the cuts in this round by $\eta^2 k^2$ with
$\eta=o(1)$ positive. At most $\eta k$ remaining vertices per component
lose more than $\eta k$ neighbours. Drop their designations unless
their new degree is still at least $k$.

Since $Q$ removed $k/2+o(k)$ designations and $k+o(k)$ vertices,
the same lower bound of half minus $o(k)$ holds in each remainder.
If it has no designation its order is $o(k)$, and otherwise it has
order at least $k-o(k)$ and we repeat on the entire remainder,
which need not be connected.
There are at most $81$ rounds since each removal takes at least
$k/2$ vertices. When a component is discarded in a later round, we
also discard its previously recorded sets. This still costs only $o(m)$ vertices. Thus the recorded sets cover the
collection up to $o(m)$ vertices, and each has $k/2+o(k)$ designations
at extraction. The total number of designations dropped is $o(m)$.

\emph{Balancing the components.}
Write $s_R=|Z\cap R|-|R|/2$ for the initial signed surplus of a
component $R$. First apply the preceding procedure to the components
with $s_R>0$, all of order at most $40k$. On summing the bounds on
the recorded sets and the exceptional vertices we get
$\sum_R(s_R)_+=o(m)$. But $\sum_R s_R=|Z|-m/2\ge-o(m)$.
Hence $\sum_R(-s_R)_+=o(m)$ as well. Components larger than $40k$
have fewer than $13k$ designations and so account for only $o(m)$
vertices. Discard these and those with $s_R<-\lambda |R|$, choosing
$\lambda\downarrow0$ slowly enough that the total discarded order
is $o(m)$. Apply the procedure afresh to the remaining components
with their original designations.

In the resulting sets $Q$, only $o(m)$ high vertices in total were
undesignated at extraction. Discard sets containing more than
$\lambda' k$ such vertices, at cost $o(m)$ for suitably slow
$\lambda'\downarrow0$, and remove the remaining undesignated high
vertices. In each surviving set take the designated vertices for
$A$ and the ordinary vertices for $B$. By \eqref{eq:localholes}
we may delete $o(k)$ vertices per set to make all required miss
counts $o(k)$, just as in Corollary~\ref{cor:deficiency}. This costs
$o(m)$ vertices in total and gives the asserted blocks.
\end{proof}
\subsection{The size of the covers}\label{sec:sharpen}

The localization argument needed only the coarse bound $3k$. To
obtain the sharp bound we follow Pokrovskiy \cite[\S5]{Covers} in
first reducing to graphs with small covers. The point here is that
one sample of the independent set outside the cover detects the
cost of every relevant partition of the cover at once.

\begin{proposition}\label{prop:optimal}
Suppose $\bw(T)=o(k)$. In Theorem~\ref{thm:decomp}\textup{(iv)}
we may replace $3k$ by $k+o(k)$, or by $|Y_T|+o(k)$ for bipartite hosts.
Both bounds are best possible up to $o(k)$.
\end{proposition}
\begin{proof}
Put $b=|Y_T|$ for bipartite hosts and $b=k$ otherwise.
Fix $0<\eta<1$. After the deletions in \textup{(iv)}, consider a
component $D$ of order $m$ with a cover $M$ of size at most $3k$.
We will delete at most $\eta km$ further edges to obtain components
with covers of size at most $b+\eta k$.

First consider any $T$-free graph of order $m\le Ck$, with $C$ fixed,
bipartite if we seek the smaller bound. We may assume $m\ge k/2$,
since otherwise the whole vertex set suffices. Apply the regularity
lemma \cite[Theorem~5.11 of v5]{HP}, respecting the two parts in
the bipartite case. Retain only regular pairs
of density at least $p$ between distinct nonexceptional clusters.
Choose $p$ small in terms of $C,\eta$, then $\eps<\eta p/200$,
and require at least $1/\eps$ clusters. This costs
$O((p+\eps)m^2)\le\eta km$ edges and the common cluster size
$s$ is bounded below by a positive constant times $k$.

In a bipartite component of the reduced graph, a maximum matching
has fewer than $(b+\eta k)/s$ edges by Lemma~\ref{lem:match}(ii),
orienting it from one side. In a nonbipartite component use a
matching in its bipartite double cover and Lemma~\ref{lem:match}(i).
Here $b=k$ and the same bound holds. In either case K\H{o}nig's
theorem gives a cover of the indicated size in clusters. In the
double cover take each cluster with at least one copy selected.
Their union meets every retained edge of the component.

Return to $D$. Put $I=V(D)\setminus M$ and
$L=\lceil4000/\eta^2\rceil$. If $|I|<Lk$, the first case applies with
$C=L+3$. Otherwise sample $Lk$ vertices $I'$ uniformly without
replacement from $I$. For a partition $\mathcal P$ of $M$ into at
most eleven classes, let
\[
 f_{\mathcal P}(y)=|N_D(y)\cap M|-\max_{P\in\mathcal P}|N_D(y)\cap P|\qquad(y\in I).
\]
This is the cost of keeping neighbours of $y$ in a single class.
We may choose $I'$ so that for every such partition the means of
$f_{\mathcal P}$ on $I'$ and $I$ differ by at most $\eta k/10$.
Indeed $0\le f_{\mathcal P}\le3k$, so by Hoeffding's inequality
for sampling without replacement \cite[\S6]{Hoeffding} the probability
of any failure is at most
$2\cdot11^{3k}\exp(-\eta^2Lk/450)<1$.

On the sample graph $D[M,I']$ of surviving cross edges, apply the
first case with $C=L+3$ and tolerance $\eta/10$. In each resulting
component choose a cover of size at most $b+\eta k/10$. Still in the
sample, delete all remaining edges at vertices of $M$ outside the
chosen covers. Each such vertex has
at most $b+\eta k/10$ remaining neighbours, all in its component's
cover, so this costs at most $6k^2$ edges.

Group the covered vertices of $M$ by component and give the others
singleton classes. Merge any two classes whose union has size at
most $b+\eta k$ until this is impossible. At most eleven classes
remain, since six disjoint pairs would use more than $6b\ge3k$
vertices. Each sampled vertex now has all its remaining neighbours
in one class. For this partition $\mathcal P$ the sample mean is at most
\[
 \frac{(\eta/10)k(L+3)k+6k^2}{Lk}\le 2\eta k/5.
\]
Thus the mean on $I$ is at most $\eta k/2$. Carry only the partition back
to $D$. Delete the edges
within $M$ and, for each $y\in I$, retain only its edges to a class
in which it has the most neighbours. This costs at most
$9k^2/2+\eta k|I|/2\le\eta km$. Each component is covered by one
class. Summing over $D$ and letting $\eta$ tend to zero proves the
bounds.

For sharpness use $K_k$ and, in the bipartite case,
$K_{b-1,b-1}$. The first has too few vertices and the second has neither shore large enough for $Y_T$. After $o(k^2)$ deletions all but
$o(k)$ vertices still lie in one component, since a cut with both
sides of linear size costs $\Omega(k^2)$ edges. In the clique a
cover of that component misses only $o(k)$ vertices. In the
bipartite graph it misses only $o(k)$ vertices on at least one
shore, for otherwise all edges between two linear sets would
have been deleted.
\end{proof}
\section{Surplus and lost degree}\label{sec:robust}

Removing blocks can cost a high vertex a positive fraction of its
neighbours. In the final count we shall pay for the total shortfall
using the surplus $S$ of high vertices over half the remaining order.
Even an additive $o(k^2)$ error could exceed $kS$ when $S$ is bounded.
We need a bound proportional to $kS$, with a coefficient independent
of the block tolerance.

\begin{lemma}\label{lem:robust}
Fix $\delta>0$, put $\delta_0=\min\{\delta,1/10\}$ and set
$c_*=10^{-12}\delta_0$. Suppose that $G$ omits $T$ along a sequence
with $k\to\infty$, $\bw(T)=o(k)$ and $\ell\ge\delta k$.
For nonempty $X\subseteq V(G)$ let $F=X\cap H$ and
$S=|F|-|X|/2$. If
\[
 S\ge0,\qquad
 \sum_{x\in F}(k-d_{G[X]}(x))_+\le c_* k S ,
\]
then $S=o(|X|)$ and disjoint blocks of tolerance $o(1)$ in $X$
cover all but $o(|X|)$ vertices of $X$. In particular, for any fixed
$\theta>0$ there is a block of tolerance $\theta$ in $X$ for all
sufficiently large $k$.
\end{lemma}

The key case will be a reduced graph with two groups of clusters.
We want to put a vertex cover of the tree into the first group, and
to distribute the load evenly within each group. Independent choices
for siblings could leave a parent with too many regularity tests.
Instead, siblings going to the same group will share a single choice.

\begin{lemma}\label{lem:groups}
Let $J$ be a subgraph of $G$. Partition disjoint clusters in $J$ of common size
$s\ge c_0 k$ and total order at most $40k$ into two nonempty groups $P,Q$.
In a graph on the clusters let each edge represent an $\eps$-regular
pair of density at least $p$ in $J$.
Each cluster in $P$ is adjacent to at least $19/20$ of the clusters
in each group, counting itself as missing in $P$. Each cluster in $Q$
is adjacent to at least $19/20$ of the clusters in $P$.

Prescribe a group for each vertex of a connected subtree of $T$,
with no edge having both ends assigned to $Q$. Suppose that each group's order
exceeds its demand by at least $\beta k$. For fixed $0<\beta,p\le1$,
$\eps<\beta p/1000$ and fixed $c_0>0$, the subtree embeds in $J$ as prescribed
for large $k$ if $\bw(T)=o(k)$.
\end{lemma}

\begin{proof}
For each permitted transition between groups of $a$ and $b$ clusters
we construct a stochastic matrix supported on edges that takes the
uniform law to the uniform law. Start a coupling with row sums $1/a$
and column sums $1/b$ by giving each edge mass $1/(2ab)$.
Residual row demands lie between $1/(2a)$ and $21/(40a)$, and
similarly for columns. More than $a/20$ rows together see all columns.
A nonempty set of at most $a/20$ rows demands at most $21/800$ and sees
columns of residual capacity at least $19/40$. Thus the weighted Hall
condition holds and the coupling can be completed. Multiply by $a$
to obtain the matrix. Any two rows have at least $9b/10$ common
neighbours, each receiving probability at least $1/(2b)$ from either
row. Coupling this common mass contracts total variation by a factor
at most $11/20$ per step.

Root the subtree at its first vertex in the order of Lemma~\ref{lem:order}
and choose its cluster uniformly in its group. At each parent use
fresh randomness to sample one cluster for all its children in $P$
and one for all its children in $Q$, as needed, using the corresponding
transition matrices. Each marginal is uniform in its group.
For a fixed cluster, the indicators of assignment to it at vertices
at distance $r\ge2$ have covariance of absolute value at most
$(11/20)^{\lceil r/2\rceil-1}$. For an ancestor pair this follows by
contraction down the path. Otherwise condition on the cluster at the
last common ancestor and the first clusters on both paths, even if these
are the same. The remaining choices on the paths are conditionally
independent. On the longer path the conditional terminal law differs
from uniform in total variation by at most the stated bound, giving
the covariance estimate by centring that indicator.

Every fixed-radius ball has order $o(k)$. Thus pairs within any fixed
distance contribute $o(k^2)$ to the load variance, and letting that
distance grow gives variance $o(k^2)$ in total. Each expected load is
at most $(1-\beta/40)s$. Since $s\ge c_0k$ and there are at most
$40/c_0$ clusters, Chebyshev's inequality and the union bound give
an assignment leaving at least $\beta s/80$ places free in each.
Embed in the restricted order as in Lemma~\ref{lem:match}, testing
typicality in $J$ into at most two unused sets per parent. These tests
exclude at most $2\eps s$ choices, whereas a child has at least
$(p-\eps)\beta s/80-w>2\eps s$ choices from its parent.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:robust}]
Once $S=o(|X|)$, the total shortfall is $o(k|X|)$, so
Lemma~\ref{lem:extract} gives the conclusion. This includes $S=0$,
when there is no loss. Suppose therefore that $S\ge\sigma|X|$ along a
subsequence for some fixed $\sigma>0$. Write $c=c_*$.

\smallskip
\noindent\emph{Selecting a component.}
Apply Theorem~\ref{thm:decomp} to $G[X]$, deleting $o(k|X|)$ edges
to give components with vertex covers of size at most $3k$. For each
component $R$ put
\[
 t_R=|F\cap V(R)|-|R|/2,\qquad
 b_R=\sum_{x\in F\cap V(R)}(k-d_R(x))_+ .
\]
Each deletion adds at most two to the total loss. Hence
$\sum_R(t_R-b_R/(2ck))\ge S/2-o(|X|)$.
Choose $R$ with $t_R-b_R/(2ck)\ge\sigma|R|/3$.
At most $20ct_R$ of its high vertices have degree below $0.9k$
in $R$. Thus more than half of $R$ has degree at least $0.9k$
and lies in $F$. In particular $|R|\ge0.9k$, and $|R|\le40k$
by Lemma~\ref{lem:peel}.

Write $Z=F\cap V(R)$. If $Z$ spans at most $10^{-4}k^2$ edges of $R$,
the sum of positive shortfalls from $k$ across the cut on its side
is at most $b_R+2\cdot10^{-4}k^2<0.0003k^2$. The opposite side is
smaller and all its degrees are below $k$. Subtracting the crossing
edge count from $k|V(R)\setminus Z|$ therefore gives the same bound
there. Removing vertices with crossing shortfall at least $0.1k$
costs at most $0.003k$ on either side. The remaining minimum crossing
degree exceeds $k/2$, giving the embedding described before
Lemma~\ref{lem:peel}, with the smaller colour on the high side.
Otherwise peeling $R[Z]$ gives a subgraph of minimum degree at least
$10^{-4}k/40$. If the smaller colour had size below $10^{-6}k$,
the nonleaves, numbering at most twice this size, would embed greedily
there and we could restore the leaves in $G$. Thus both colours have
size at least $10^{-6}k$.

\smallskip
\noindent\emph{Passing to regular pairs.}
Fix
\[
 \eta=10^{-7},\qquad \gamma=c\sigma/20,\qquad
 \beta=\min\{\sigma,\delta_0\}/100 .
\]
Partition $R$ as in the proof of Lemma~\ref{lem:local}, respecting
the nonempty parts of $Z,V(R)\setminus Z$. Call all clusters in $Z$
high. We test regularity and typicality in $R$ throughout.
Take the density threshold $p$
sufficiently small in terms of $c,\sigma$ and then
$\eps<\min\{p^2,\gamma p/200,\beta p/1000\}$. Require at least
$40/\beta+1$ clusters, so the common size $s$ satisfies $s/k<\beta$.
The upper bound on the cluster count is fixed before $k$ grows.

We now divide the measures in Section~\ref{sec:local} by $k$.
Thus each cluster has mass $s/k$, and a matching of $j$ edges has
mass $js/k$. Write $\mu$ for this measure on cluster sets.
For each reduced component $W$ let $m=\mu(W)$, let $h$ be its high
mass and define its surplus and loss by
\[
 \tau=h-m/2,\qquad
 B=\sum_{U\text{ high in }W}\frac{s}{k}
                 \bigl(1-\mu(N_W(U))\bigr)_+ .
\]
After the regularity deletions each vertex of $U$ has degree at most
$k\mu(N_W(U))$. Charging both ends of every deleted edge as in
\eqref{par:reg} gives $\sum_W B\le b_R/k^2+O(p)$, while
$\sum_W\tau=t_R/k+O(\eps)$ by the exceptional set bound.
Consequently
\[
 \sum_W\bigl(\tau-B/(4c)\bigr)
 \ge t_R/(2k)-O(p/c+\eps)\ge \sigma|R|/(8k).
\]
As $\sum_W m\le |R|/k$, choose $W$ with $\tau-B/(4c)\ge\sigma m/8$. Since
$h(1-m)_+\le B\le4c\tau$, we have $m\ge1-4c$ and hence
$\sigma/9\le\tau\le20$. Using $m\ge1-4c\tau/h$ gives
\[
 h\ge 1/2+(1-5c)\tau .
\]

\smallskip
\noindent\emph{The matching alternatives.}
If $W$ is bipartite, both shores have mass at least $1-\eta$.
Indeed, if one is smaller, the high mass opposite it is at most
$4c\tau/\eta<\tau$. The first shore then contains more than $m/2$
high mass, so the opposite shore is even smaller. Every high cluster
would lose at least $\eta$ in neighbourhood mass, contradicting
$B\le4c\tau$. Now $h\ge1-\eta+\tau$. A vertex cover of mass below
$1-2\eta$ misses at least $\tau$ high mass, each such cluster losing
at least $2\eta$, again impossible. K\H{o}nig's theorem gives a
matching of mass at least $1-2\eta$. Orient it from the same part
throughout. As the larger colour has size at most $k+1-10^{-6}k$,
Lemma~\ref{lem:match}(ii) with slack $\gamma$ embeds $T$.

Otherwise the bipartite double cover of $W$ has a vertex cover of
mass at most $1+\gamma$, by K\H{o}nig's theorem and
Lemma~\ref{lem:match}(i). Let $A,I,C$ be the clusters with two, one and
zero selected copies, respectively. Write $u=\mu(A)+\mu(I)$.
Then $u+\mu(A)\le1+\gamma$ and $C$ sees only $A$. Since
$\mu(A)\le(1+\gamma)/2$, the high mass in $C$ is at most $9c\tau$.
Since $I$ has no neighbours in $C$, the high mass $h_1$ in $I$ satisfies
\[
 h_1\ge h-9c\tau-(1+\gamma)/2\ge0.9\tau,\qquad
 h_1(1-u)_+\le4c\tau .
\]
First this gives $u\ge1-5c$, so $\mu(A)\le5c+\gamma$ and
$h_1\ge0.49$. Using the second inequality again now bounds the error
in proportion to the surplus, however small that surplus may be.
Indeed, as $\gamma<c\tau$,
\[
 u\ge1-9c\tau,\qquad \mu(A)\le10c\tau,\qquad
 \mu(I)\ge1-19c\tau,\qquad h_1\ge1/2+0.97\tau .
\]

For each high $U\in I$, $N_W(U)\subseteq A\cup I$, so the missing mass in $I$ is at most
$u-\mu(N_W(U))$. Thus the missing incidence from high clusters of $I$
into $I$, weighted by the product of the two masses, is at most
$B+\gamma h_1\le6c\tau$ since $h_1\le u<2$. Remove high clusters missing more than
$0.01$ mass in $I$ and all clusters of $I$ missing more than $0.01$
mass among its original high clusters. This costs at most $1200c\tau$.
From the surviving high clusters take a group $P$ of mass
$1/2+\min\{\tau/4,\delta_0/20\}$ rounded up to the next multiple of
$s/k$. Let $Q$ consist of all other survivors. Since $s/k<\beta$ and
$\tau\le20$, we have $\mu(Q)\ge1/2-\delta_0/10$.
Both masses exceed $0.4$, so the missing fractions within $P$ and
across $P,Q$ are below $1/20$.

Delete all original leaves of $T$. Prescribe $P$ for a minimum vertex
cover of $T$ avoiding leaves, then add nonleaves to this group until
it has $\lfloor d/2\rfloor$ vertices or none remain to add. Prescribe
$Q$ for the rest, at most $\max\{0,(1/2-\delta)k+2\}$ vertices
forming an independent set. Both groups have slack at least $\beta k$
for large $k$, since $\tau\ge\sigma/9$. Lemma~\ref{lem:groups}
embeds the nonleaves. Every leaf parent is in the cover, so we can
restore all leaves at high vertices in $G$, a contradiction.
\end{proof}
\section{Trees with a positive proportion of leaves}\label{sec:many}

Even when every high vertex of a block sees the whole block apart from
itself, the high shore can be one vertex short of accommodating a
minimum cover of the tree.  We use edges leaving the block
in two ways.  One such edge can accommodate a leaf and its parent, while
several edges at one vertex can take whole branches of the tree outside.
If neither construction works, the median condition will force another
block or make each enlarged block a complete split graph.

\begin{proposition}\label{prop:many}
Fix $\delta>0$.  There is no sequence of median hosts omitting trees $T$
with $k\to\infty$, $\bw(T)=o(k)$ and $\ell\ge\delta k$.
\end{proposition}

Suppose such a sequence exists.  Retain an edge-minimal spanning subgraph in
which every vertex of $H$ still has degree at least $k$, and call it $G$.
Thus $O$ is independent and every high vertex with an ordinary neighbour
has degree exactly $k$.  Write $\Delta=\Delta(T)$ and let $r_2$ be the
largest order of a radius-two ball in $T$.  Both are $o(k)$, as is the
largest order of a radius-three ball.

With $c_*$ from Lemma~\ref{lem:robust}, fix an integer $M_0>1000/\delta$
and choose
\[
 0<\eta<10^{-4}/M_0,\qquad 0<q,\gamma<10^{-5}c_*\eta,\qquad
 0<\alpha<\min\{q,\eta/100\},\qquad 0<\rho<\gamma .
\]
Take an integer $M>\max\{M_0,10^4/\gamma\}$ and then fix
$0<\theta<10^{-7}\min\{\alpha,\gamma,\delta,\eta\}/M^2$.
All estimates below hold for sufficiently large $k$.

\subsection{Three ways to complete an embedding}

By Lemma~\ref{lem:robust} applied to $V(G)$, there is a block $(A,B)$
of tolerance $\theta$.  If $K\le k/2-5\theta k$, put a minimum cover
avoiding leaves in $A$ and the other nonleaves in $B$.  Each demand
is at most $K$, since $D=d-2K\le\ell$.  Greedy embedding in parent-first
order and restoration of the leaves at high parents suffice.  We may
therefore assume
\begin{equation}\label{eq:many-def}
 D\le 11\theta k .
\end{equation}
Fix a maximum matching of $T$ exposing only leaves.

For any such block put $a=|A|$ and enlarge its shores by taking
\begin{align*}
 C&=\{x\in H\setminus A:d_B(x)\ge\gamma k\},&
 B^+&=\{y\in O\setminus B:d_A(y)\ge(1-\eta)a\},\\
 A'&=A\cup C,& B'&=B\cup B^+ .
\end{align*}
Write $S=A'\cup B'$, $h=|A'|$, $L=\lfloor d/2\rfloor+1$ and
$g=L-h$.  The number $L$ bounds the high vertices needed in a placement
that divides the leaves between the two shores.  A vertex of $C$ has
many neighbours in $B$ but may have none in $A$.

\begin{lemma}\label{lem:many-place}
Each of the following conditions suffices to embed $T$ in $G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $g\le0$.
\item $g>0$ and there is a matching of size $2g$ between $B'$ and
$H\setminus A'$.  For $g=1$ a single edge suffices.
\item $g>0$ and for some $v\in V(T)$ and $x\in S$ a union of components
of $T-v$ of total order at most $100\theta k$ embeds outside $S$, with
all neighbours of $v$ in that union mapped to neighbours of $x$.
The number of matching edges wholly in the union must be at least
\[
 \begin{cases}
 g+2 & x\in A,\\
 g+2+\Delta & x\in B',\\
 g+3 & x\in C,\ d_A(x)\ge\gamma k,\\
 g+3+r_2 & x\in C,\ d_A(x)<\gamma k .
 \end{cases}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Dividing the leaves.}
We partition $V(T)$ into classes $P,Q$ intended for high and ordinary
vertices respectively.  Contract each matched pair and absorb every
exposed leaf into its parent's pair.  Weight each resulting vertex by
the number of original leaves it contains.  Choose a weighted centroid,
so each branch off it has weight at most $\ell/2$.  Such a vertex is
found by moving towards a branch of weight greater than $\ell/2$ as
long as one exists.

Put both members of the centroid pair in $P$ and their exposed leaves
in $Q$.  In each remaining branch, expanded back to the original tree,
use a proper two-colouring.  Each branch contributes a difference of
leaf counts of absolute value at most $\ell/2$.  Choose its sign
opposite to the running difference over the branches already coloured.
The final absolute difference over the branches is at most $\ell/2$.
Reversing all branches together preserves this bound and interchanges
the two counts of exposed leaves off the centroid.  We can therefore put
at most $\lfloor D/2\rfloor$ exposed leaves in $P$.  Every matched
pair except the centroid contributes one vertex to each class, so
\[
 K+1\le |P|\le K+1+\lfloor D/2\rfloor=L .
\]
The centroid accounts for at most $D+2$ original leaves.  Thus each
class contains between $\ell/4-D-2$ and $3\ell/4+D+2$ original leaves.
The set $Q$ is independent and all edges within $P$ meet the centroid pair.

In (iii) remove the already embedded components and prescribe $v$ at $x$.
For $x\in A'$ put $v$ in $P$.  If $x\in C$ has fewer than $\gamma k$
neighbours in $A$, also put all retained neighbours of $v$
in $Q$ and all vertices at distance two from $v$ in the remaining
tree in $P$.  For $x\in B'$ put $v$ in $Q$ and its retained neighbours
in $P$.  These changes preserve independence of $Q$.  The respective
increases in $|P|$ are at most one, $r_2$ in the exceptional case, or
$\Delta$ for $x\in B'$.  Each removed matching edge saved at least
one member of $P$, so $|P|\le h$ now.  All new edges within $P$ lie
in the radius-three ball about $v$.

Defer every remaining original leaf in $Q$ except a prescribed vertex.
Its parent belongs to $P$.  Even after the removal of $100\theta k$
vertices and the changes within one ball, at least
$\ell/4-D-2-100\theta k-o(k)$ leaves can be deferred.
Since originally $|Q|\le K+D$, the remaining demand in $Q$ is at most
$|B|-\delta k/8$ by~\eqref{eq:many-def}.

\emph{The first placements.}
Work in the tree left after deferral.  Call a vertex heavy if its
degree in the original tree exceeds $M$, and light otherwise.
Select all heavy vertices, both ends of every edge within $P$, and
the prescribed vertex $v$ if present.  If its prescribed image lies
in $C$, select all remaining neighbours of $v$ as well.  For each
selected vertex belonging to $Q$, add all its remaining neighbours.
This last step adds only vertices of $P$, since $Q$ is independent.
Thus in the forest induced by the resulting set, every vertex of $Q$
has its entire remaining neighbourhood.

The forest uses at most $2k/M+o(k)$ vertices of $Q$ and at most $0.80K$
of $P$.  For the latter bound consider the original partition, before
any removals or changes.  The degree sum over $Q$ is at most $k$ by
independence, and $|Q|\ge d-L$.  If $\ell_Q$ counts its original leaves,
then
\[
 \sum_{u\in Q}(d_T(u)-2)_+\le \ell_Q+2,\qquad
 \sum_{\substack{u\in Q\\ d_T(u)>M}}d_T(u)
 \le \left(1+\frac{2}{M-1}\right)(\ell_Q+2).
\]
Here $\ell_Q\le3\ell/4+D+2$ and $\ell\le K+D$ since each pair
contains at most one leaf.  Add at most $2k/M$ heavy vertices of $P$.
All other contributions lie within distance one of the centroid pair
or distance three of $v$, including the neighbours of heavy vertices
moved into $Q$.  These contribute only $o(k)$ vertices, giving the
stated bounds by~\eqref{eq:many-def}.

In (ii) take $2g$ trials, or one if $g=1$.  For each trial choose a
different matched leaf in $P$ outside the centroid pair whose matched parent
lies in $Q$ and has degree at most $M_0$.  There are enough choices.
At most $D$ leaves are exposed, matched parents are distinct, and at
most $2k/M_0$ parents exceed this degree bound, whereas
$g\le\theta k+2$.  In (ii) there is no prescribed vertex, so the
light parent in $Q$ is outside the forest.  Its matched leaf is
outside too, since it has no other neighbour.
Assign a different edge of the host matching to each trial, reserving
its $B'$ endpoint for the parent and the other for the leaf.
Add all other neighbours of these parents to the induced forest.
Only vertices of $P$ are added, at most $2gM_0$ of them, keeping
their count below $0.82K$.

Embed the forest in $A,B$ according to class, except for the prescribed
image, and avoid all trial reservations.  Start with the prescribed
vertex if present and place its forest neighbours first.  Each has at
least $\gamma k$ choices before exclusions, by the changes made for
$x\in C$ and by the definition of $B^+$.  There are only $o(k)$ such
neighbours.  Proceed in parent-first order in each component.  Every
subsequent step has at least $0.05k$ choices, since the forest counts
and reservations leave this much room even after excluding $\theta k$
nonneighbours.

In (ii) choose uniformly among the available images at each step.
A trial fails only if another neighbour of its parent has image
nonadjacent to the reserved $B'$ endpoint.  Conditional on any history,
each such step fails this test with probability at most
$20\max\{\eta,\theta\}$.  The failure probability per trial is at
most $20M_0\max\{\eta,\theta\}<1/2$.  Different parents may share
neighbours, but linearity of expectation gives more than $g$ expected
successes in $2g$ trials.  For $g=1$ the single trial succeeds with
positive probability.  Take an embedding with at least $g$ successes,
place exactly $g$ successful pairs as reserved and release the other
reservations.

\emph{Using the extra high vertices.}
Every placed vertex of $Q$ now has all its remaining neighbours
placed.  This holds by construction in the forest, and each retained
trial supplied its parent's last missing neighbour.  Both ends of
every edge within $P$ were in the forest.
Thus every unplaced vertex of $P$ is light and has only unplaced
light neighbours in $Q$.

Let $t$ be the excess, if positive, of the number of unplaced vertices
of $P$ over the unused places in $A$.  There are at least $t$ unused
vertices in $C$, since the demand is at most $h$ in (i) and (iii),
and (ii) has already placed $g$ members of $P$ outside $A'$.
Also $t\le (L-a)_+\le2\theta k$.  When $t>0$ there are at least
$0.05k$ unplaced vertices of $P$, by the bound
on the forest in $A$.  Choose $t$ with pairwise disjoint remaining
neighbourhoods, since each choice excludes at most $M^2+1$ candidates.

If a chosen vertex is a released trial leaf, its parent in $Q$
already has all its other neighbours in $A$.
Map these $t$ vertices to unused vertices of $C$ and let $Q_0$ be
the union of their remaining neighbourhoods.  No vertex of $Q_0$
can be adjacent to a prescribed $v$ with $x\in C$, since all such
neighbours of $v$ were placed in the forest.  Put every still unplaced
neighbour of $Q_0$ into $A$, once each.  There are enough places by
the definition of $t$. In (ii) the only vertices of $P$ placed outside
$A'$ are successful trial leaves, whose parents are already placed.
In (iii) we work in the remaining tree after setting aside the embedded
branches. Thus we can now place $Q_0$ in $B$. Each vertex needs
adjacency to just one chosen vertex of $C$ and at most $M$ vertices
of $A$, so it has at least $\gamma k-M\theta k$ choices
before excluding used vertices.  These exclusions number at most
$2k/M+o(k)+g_++Mt$. There is room by
the choices of $M$ and $\theta$.  Since all neighbours of $Q_0$ are
now placed, the remaining vertices of $P$ still have no placed
neighbour and can fill unused places in $A$ arbitrarily.
Each remaining vertex of $Q$
has at most $M$ neighbours, all mapped into $A$, so the slack
$\delta k/8>M\theta k$ in $B$ suffices.  Restore the deferred leaves
at their high parents.
\end{proof}

\subsection{Edges leaving a maximal family of blocks}

Choose a maximal disjoint family $(A_i,B_i)$ of blocks of tolerance
$\theta$.  The family is nonempty.  Use subscripts $i$ for the sets
and numbers defined above, and put $b'_i=|B'_i|$.  By
Lemma~\ref{lem:many-place}(i),
\[
 1\le g_i\le\theta k+2,\qquad |C_i|\le2\theta k,\qquad
 |B_i^+|\le5\theta k .
\]
Indeed $h_i\le\lfloor d/2\rfloor$ gives the first two bounds.
For the last, each vertex of $A_i$ has ordinary neighbours in $B_i$,
hence degree exactly $k$, and at least $k-3\theta k-1$ neighbours
in $A_i\cup B_i$.  Counting edges from $A_i$ to $B_i^+$ gives
$(1-\eta)a_i|B_i^+|\le a_i(3\theta k+1)$.

The enlarged sets $S_i$ are still disjoint.  A common vertex would
have at least $\gamma k$ neighbours in each of two disjoint original
blocks.  Map a centroid of $T$ there.  Group the components off the
centroid into two families of order at most $3d/4$ each, accumulating
components until the first family reaches $d/4$.  Each component
has order at most $d/2$.  In the corresponding block place each
component root at a distinct neighbour of the centroid image, possible
since $\Delta=o(k)$.  Continue across the two shores according to
the colouring fixed by each root.  Each intact matching edge uses
one place on each shore.  Apart from the $D$ exposed vertices,
only the mate of the centroid can lack its partner.  Thus each shore
receives at most $3d/8+D+1$ vertices and greedy placement succeeds
by~\eqref{eq:many-def}, avoiding the centroid image throughout.
This contradicts the omission of $T$.

Set $Z=\bigcup_i S_i$ and $X=V(G)\setminus Z$.  From $G[X]$ delete
vertices of current degree less than $qk$ until the remaining set $U$
is empty or has minimum degree at least $qk$.  For $W=X\setminus U$,
\begin{equation}\label{eq:many-peel}
 e(W)+e(W,U)\le qk|W|,\qquad d_U(y)<qk\quad(y\in W).
\end{equation}
For each $i$ put
\[
 R_i=U\cup(Z\setminus S_i),\quad
 Y_i=R_i\cup\{y\in W:d_{R_i}(y)\ge\alpha k\},\quad W_i=W\setminus Y_i.
\]
Any rooted forest of order at most $100\theta k$ with roots already
placed distinctly in $Y_i$ can be completed outside $S_i$.  Indeed
every vertex of $Y_i$ has at least $\min\{q,\gamma,\alpha\}k$
neighbours in $R_i$, using the original block inside each $S_j$
with $j\ne i$.  Hold all roots and place the other vertices greedily
in $R_i$.

\begin{lemma}\label{lem:many-pivot}
For every $i$ we have
\begin{align*}
 d_{Y_i}(x)&<\lceil\rho g_i\rceil
     &&(x\in A'_i,\ d_{A_i}(x)\ge\gamma k),\\
 d_{Y_i}(x)&\le\Delta &&(x\in S_i).
\end{align*}
\end{lemma}

\begin{proof}
Root $T$ arbitrarily and choose a deepest vertex $v$ whose descendant
subtree has more than $40\theta k$ vertices.  Each child subtree
has at most $40\theta k$ vertices.  Together they contain at least
$(40\theta k-D-1)/2-1$ whole matching edges, allowing for an edge
leaving the descendant subtree and one incident to $v$.
Fix an integer $m>5/\rho$.  Child subtrees with fewer than $m$
whole matching edges contribute at most $m\Delta=o(k)$ of them.
By~\eqref{eq:many-def} the others supply more than $10\theta k$.

Select from these latter subtrees until the number of whole matching
edges first reaches $s=g_i+3$ for the first assertion or
$s=g_i+3+r_2$ for the second.  Before the last addition the total
order is at most $2s+D+1$, since only one matching edge can run
to $v$.  Including the last subtree it is below $100\theta k$.
For the first assertion at most $\lceil s/m\rceil\le\lceil\rho g_i\rceil$
subtrees are needed, and for the second at most $\Delta$.
A violation gives enough distinct neighbours of $x$ in $Y_i$ for
their roots.  Complete the selected subtrees outside $S_i$ as above.
Lemma~\ref{lem:many-place}(iii) with $v$ at $x$ now applies, since
$r_2\ge\Delta$ in the second case.
\end{proof}

\subsection{The median count on the remaining vertices}

We want to apply Lemma~\ref{lem:robust} to $U$.
We first bound the degree lost to the enlarged blocks, then show
that the surplus of high vertices in $U$ covers this loss, even when
the surplus is zero. Write
\[
 F=X\cap H,\qquad J=F\cap\bigcap_i Y_i,\qquad
 M_*=\sum_i(d-2h_i).
\]
Since $d-2h_i=2(g_i-1)+(d\bmod 2)$, each summand is nonnegative
and is at least $g_i$ if $g_i\ge2$.  When $g_i=1$, the summand may
vanish, but Lemma~\ref{lem:many-pivot} gives $d_{Y_i}(x)=0$ for
every $x\in A'_i$ with $d_{A_i}(x)\ge\gamma k$, including all of
$A_i$.  The other vertices of $C_i$ require a separate count below.
Lemma~\ref{lem:many-place}(ii) also excludes even one edge from $B'_i$
to $H\setminus A'_i$ when $g_i=1$.

First we count edges from $Z$ to the high vertices of $X$ in every $Y_i$. We claim that
\begin{equation}\label{eq:many-j}
 e(Z,J)\le5\gamma kM_*+o(k)|W|.
\end{equation}
The vertices of $A'_i$ with at least $\gamma k$ neighbours in $A_i$,
including all of $A_i$, contribute at most $\rho kM_*$ in total.
Indeed the first bound of Lemma~\ref{lem:many-pivot} gives fewer
than $\rho g_i$ neighbours per vertex by integrality.

For $g_i\ge2$ the bipartite graph between $B'_i$ and $J$ has a cover
of size less than $2g_i$ by K\H{o}nig's theorem and
Lemma~\ref{lem:many-place}(ii).  Each cover vertex in $B'_i$ sees at
most $\Delta=o(k)$ vertices of $J$.  A vertex of $J$ has fewer than
$\gamma k$ neighbours in $B_i$, since it is outside $C_i$, and at
most $5\theta k$ in $B_i^+$.  This gives at most $4\gamma kM_*$
edges over all $i$.

Each remaining vertex of $A'_i$ lies in $C_i$ and sees fewer than
$\gamma k$ vertices of $A_i$.  Since it is high, it has at least
$0.4k$ neighbours outside $S_i$, hence at least $0.3k$ in $W_i$
by Lemma~\ref{lem:many-pivot}.  But
\[
 \sum_i e(C_i,W_i)\le (2\theta+\alpha)k|W|.
\]
For any contributing $y$ fix one $i$ with $y\in W_i$.  It sees at
most $2\theta k$ vertices of $C_i$ and fewer than $\alpha k$ in all
other enlarged blocks together.  Thus only $O(|W|)$ high vertices
remain to be counted and each sees at most $\Delta$ vertices of $J$.
This proves~\eqref{eq:many-j}.

Put $f_W=|F\cap W|$.  If $y\in F\cap W$ lies outside $J$, take $i$
with $y\in W_i$.
It has at most $a_i+\gamma k+|B_i^+|+|C_i|$ neighbours in $S_i$
and fewer than $\alpha k$ in $R_i$.  Hence $d_W(y)\ge0.4k$.
By~\eqref{eq:many-peel} there are at most $5q|W|$ such vertices.
More generally at most $6q|W|$ vertices $y\in W$ have $d_W(y)\ge k/3$.
All other high vertices of $W$ belong to $J$ and have at least
$0.6k$ neighbours in $Z$, since $d_U(y)<qk$.
Thus $0.6k(f_W-6q|W|)\le e(Z,J)$, so~\eqref{eq:many-j} gives
\begin{equation}\label{eq:many-w}
 f_W\le 7q|W|+10\gamma M_*.
\end{equation}

Now count from $A_i$.  Each vertex there needs at least $d-h_i-b'_i$
neighbours outside $S_i$, since it cannot see itself.  Average over
$A_i$ and sum over $i$.  Neighbours in $Y_i$ contribute at most
$\rho M_*$ by Lemma~\ref{lem:many-pivot}.  An ordinary vertex $y\in W$
contributes at most $1-\eta+3\alpha$ to the remaining sum
$\sum_{i:y\in W_i} d_{A_i}(y)/a_i$.  Indeed for any one such $i$
it misses more than $\eta a_i$ vertices of $A_i$, or it would be
in $B_i^+$.  All other terms together are at most $3\alpha$ since
$d_{R_i}(y)<\alpha k$ and $a_j\ge k/3$.  For a high vertex the
bound is $1+3\alpha$, and at most $5q|W|$ high vertices contribute.
Consequently
\begin{equation}\label{eq:many-out}
 \sum_i(d-h_i-b'_i)\le\rho M_*+(1-\eta+3\alpha+6q)|W|.
\end{equation}

The median condition gives
\[
 M_*+|U|-2|F\cap U|+|W|-2f_W\le\sum_i(d-h_i-b'_i),
\]
since the left side minus the right side is $|O|-|H|$.  Combining
\eqref{eq:many-w} and~\eqref{eq:many-out} yields
\begin{align*}
 2|F\cap U|-|U|
 &\ge (1-\rho-20\gamma)M_*+(\eta-3\alpha-20q)|W|\\
 &\ge 0.9M_*+(\eta/2)|W|.
\end{align*}
Every high vertex of $U$ lies in $J$.  By~\eqref{eq:many-peel}
and~\eqref{eq:many-j},
\begin{align*}
 \sum_{x\in F\cap U}(k-d_U(x))_+
 &\le e(Z,J)+e(W,U)\\
 &\le 5\gamma kM_*+2qk|W|
 \le c_*k\bigl(|F\cap U|-|U|/2\bigr).
\end{align*}
If $U$ is nonempty along a subsequence, Lemma~\ref{lem:robust}
supplies another block in $U$, contradicting maximality.  Hence $U$
is empty for large $k$, forcing $W=\varnothing$ and $M_*=0$.

Since there is at least one block, $d$ is even and every $h_i=d/2$,
so $g_i=1$.  Every vertex of $A'_i$ has at least $\gamma k$ neighbours
in $A_i$, since otherwise it would have $0.3k$ neighbours in $W_i$.
Lemma~\ref{lem:many-pivot} now excludes all its neighbours outside
$S_i$.  Its degree forces $b'_i\ge d/2$, and the median condition
forces equality for every $i$.  Thus every high vertex sees every
other vertex of its enlarged block.  Map a minimum cover of $T$ into
$A'_i$, fill that shore arbitrarily, and use $B'_i$ for the remaining
independent set.  This contradiction proves Proposition~\ref{prop:many}.
\section{Trees with few leaves}\label{sec:few}

A set of order $k+o(k)$ may fall short of $d$ by more than the number of
leaves we can set aside. Two high vertices with a common neighbour outside
can accommodate a vertex of degree two there. But the high vertices of
one set might have disjoint outside neighbourhoods. We first show that
for any fixed surplus parameter, disjoint surplus sets $Q_i$ can
cover only $o(n)$ vertices.
Lemma~\ref{lem:extract} then gives nearly balanced blocks $P_i$
covering almost all vertices, so we can look for short paths from
one block to another along which to move whole subtrees.

\begin{proposition}\label{prop:few}
There is no sequence of median hosts $G$ omitting $k$-edge trees $T$ with
$k\to\infty$, $\bw(T)=o(k)$ and $\ell=o(k)$.
\end{proposition}

Suppose such a sequence exists. In each host take a nonempty induced
subgraph of minimum order satisfying the median condition for $k$.
It still omits $T$. Recompute $H$ and $O$ using degrees in this
subgraph, then delete all edges within $O$. This preserves every degree
in $H$ and cannot increase any degree in an induced subgraph.
Thus no proper nonempty induced subgraph satisfies the median condition.
Write $G$ for the resulting graph and $n$ for its order.
It is connected, since otherwise some component would satisfy
the median condition. Moreover $n/k\to\infty$. Indeed, on a subsequence
with $n/k\le M$ we would have $n\ge k+1\to\infty$ and $k>n/(2M)$,
contradicting the dense case of Hladk\'y and Piguet
\cite[Theorem~1.5]{HP}.

\subsection{Filling both shores}

Two steps of the proof may require every place in both shores, with
some images already prescribed. We first place the branching vertices
so that every subsequent repair can be made at a vertex of degree at
most two.

\begin{lemma}\label{lem:fill}
Suppose $\ell=o(k)$. Let $A,B$ be disjoint sets of size $\Omega(k)$
each. Every vertex of $A$ misses at most $e=o(k)$ vertices in each of
$A,B$, and every vertex of $B$ misses at most $e$ in $A$.
Assign the vertices of a forest $F\subseteq T$ to the shores within
their capacities, so that no edge has both ends assigned to $B$.
Prescribe distinct images in the assigned shores for $o(k)$ vertices
forming an independent set in $F$. Suppose none of these vertices has
a neighbour in $F$ of degree at least three in $T$. Then for large $k$
there is an embedding respecting the assignments and prescriptions.
\end{lemma}

\begin{proof}
First place the as yet unmapped vertices of original degree at least
three, in parent-first order in the forest they induce. There are at
most $\ell-2$ of them. Each step must respect at most one edge to a
previous image, so excludes at most $e$ choices besides the $o(k)$
occupied places. Fix these images too.

Add isolated vertices to fill vacant places. Among bijections respecting
shores and fixed images minimise the number of forest edges mapped to
nonedges. Any such edge has a free endpoint $v$ of degree at most two.
Consider exchanging the images of $v$ and a different free vertex $w$
in its shore nonadjacent to $v$ in the forest. There are $\Omega(k)$
candidates. At most $2e$ choices fail at a neighbour of $v$.

In the reverse direction the old image of $v$ misses at most $2e$
vertices in the shores allowed for neighbours of $w$, namely both
shores if $w$ is assigned to $A$, and only $A$ otherwise. The
preimages of these missing vertices have total degree at most
$4e+\ell$, since the sum of positive excesses over two in $T$ is
$\ell-2$. Only their neighbours fail this test. The two tests exclude
at most $6e+\ell=o(k)$ choices, so an exchange strictly reducing the
number of missing edges exists, a contradiction.
\end{proof}

\subsection{Counting surplus sets}

\begin{lemma}\label{lem:aggregate}
For fixed $0<\alpha<1/2$ and $\mu>0$, no subsequence admits
$\mu n/k$ or more disjoint surplus sets with parameter $\alpha$.
\end{lemma}

\begin{proof}
Suppose there are $u\ge\mu n/k$ such sets $Q_i$ along a subsequence.
Reduce $\alpha$ to at most $1/4$ and
trim as in \eqref{eq:surplustrim}, still writing $Q_i=A_i\cup B_i$.
Thus $A_i\subseteq H$, $|A_i|=\lfloor(1/2+\alpha/2)k\rfloor$ and
$d_i=d-|Q_i|\ge0$ is $o(k)$ uniformly. Each vertex in $A_i$ misses
at most $e=o(k)$ vertices of $Q_i$, and each vertex in $B_i$ misses
at most $e$ of $A_i$. Here $B_i$ may contain high vertices. Every
vertex in $A_i$ has at least $d_i$ neighbours outside $Q_i$.

\emph{Bounded leaf count.}
First suppose $\ell\le C$ on a subsequence. Choose an integer
$a>1/\mu$. Some two of the sets $Q_i$ are at distance at most $8a$. Otherwise their
balls of radius $4a$ are disjoint. From each set follow a shortest
path to another set, possible since $u\to\infty$. Among the vertices
at positions $4j,4j+1$ starting at zero, choose a high vertex for each
$0\le j<a$, using independence of $O$. The chosen vertices are at
pairwise distance at least three. Their disjoint neighbourhoods lie in
the ball, giving $n\ge uak>n$.

Map a segment of a diameter path of $T$ onto a shortest path joining
these two sets. We may take the segment in the middle third with all
its vertices of degree two. Indeed, paths from a fixed root to the leaves
cover the edges, so the diameter is at least $k/C$, and there are at
most $C-2$ vertices of degree at least three. Each tree left at an
endpoint omits at least a third of the diameter path up to rounding.
Thus, including its endpoint, it has order at most $(1-1/(4C))k$ for
large $k$ and at most $C+1$ leaves. In a nontrivial
tree of order $v$ with $f$ leaves each colour class has size at most
$(v-1+f)/2$, by summing degrees in that class.
In each set move all but $\lfloor k/2\rfloor$ vertices of $A_i$ to
$B_i$. Both shores now have size $k/2+o(k)$ and the cross bounds
still hold. Embed each tree greedily across the shores from its fixed
endpoint. Each colour leaves linear slack, and the joining path has
no internal vertex in either set.

\emph{Exterior stars and paths.}
We may now suppose $\ell\to\infty$. Fix an integer $b\ge20$ with
$3/(b-1)<\mu/10$. For each $i$ separately pack vertex-disjoint
two-edge stars with leaves in $A_i$ and centre outside $Q_i$.
Stop at $d_i$ stars or when no further star can be added. Write $t_i$
for the number packed and $m_i=d_i-t_i$ for the remaining shortfall.
Call a vertex of $A_i$ unused if it belongs to none of these stars.

We claim that some $i$ satisfies one of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $m_i\le\ell$.
\item $m_i>\ell$ and there are $\lceil m_i/(b-1)\rceil$ vertex-disjoint
paths from unused vertices of $A_i$ to sets $Q_j$ with $j\ne i$.
Each path is a single edge to $Q_j$, or has length two and ends in
$A_j$ with its internal vertex outside all the sets. A centre packed
for $i$ is allowed only as an endpoint.
\end{enumerate}

Suppose the claim fails. Then $m_i>\ell$ for every $i$. Let $W_i$ be
the vertices of a maximal disjoint family of the paths described in (ii)
for $i$. Every such path meets $W_i$, and
$|W_i|<3m_i/(b-1)$. Each unused vertex of $A_i$ claims $m_i$ distinct
neighbours outside $Q_i$ avoiding the $t_i$ centres, with weight $1/m_i$
per claim. Two unused vertices of the same $A_i$ cannot claim the same
neighbour, since we could add another star. The total weight is at least
$uk/3\ge\mu n/3$, as $t_i=o(k)$. Delete claims from $A_i$ with either
end in $W_i$. This costs at most $|W_i|(1+1/m_i)=o(k)$ per set,
hence $o(n)$ in all since $u\le 2n/k$.

Every surviving claim ends outside all sets, or it would give a
one-edge path avoiding $W_i$. At each claimed vertex $z$ choose a
claimant $x\in A_i$ with $m_i$ smallest. Every other claimant
$y\in A_j$ has $j\ne i$ and belongs to $W_i$, since $xzy$ is an
allowed path for $i$ even if $y$ is one of its centres. These $y$
are distinct and each contributes at most $1/m_i$. Thus the weight
at $z$ is at most
\[
 \frac{1+|W_i|}{m_i}\le \frac1\ell+\frac{3}{b-1}.
\]
Summing over at most $n$ vertices contradicts the surviving weight
$\mu n/3-o(n)$. This proves the claim.

\emph{Moving subtrees.}
Fix such an $i$. In (i) erase $m_i$ original leaves and keep all
$t_i$ stars. In (ii) a path may use up a star centre. We therefore
move subtrees of total order at least $m_i$ plus the number of paths used.

Root the original tree $T$ at a centroid and mark it and all vertices of degree
different from two. The radius-$(b+6)$ neighbourhood of the marks
has order $O_b(\ell)$, since the marks have
total degree $O(\ell)$ and the intervening pieces are paths.

In (ii) descend in all branches, stopping on each descent at the first vertex
at distance greater than $b+5$ from every mark. Keep this vertex as a
predecessor and cut off the subtree of its unique child. Each such
subtree begins with $b$ vertices of degree two and has order at most
$d/2$. The predecessors are at pairwise distance greater than $2b$,
since the last common ancestor of any two is marked. The uncut
vertices lie within distance $b+6$ of the marks. Thus for one colour
the subtrees with predecessors of that colour have total order at
least $d/2-o(k)$.

From this collection choose a single subtree of order at least $m_i+1$
if possible. Otherwise take subtrees until their orders $q_j$ first
satisfy $\sum_j(q_j-1)\ge m_i$. This is possible since each
$q_j-1\ge (1-1/b)q_j$ and $m_i=o(k)$. As $q_j-1\ge b-1$,
the number $r$ chosen is at
most $\lceil m_i/(b-1)\rceil$ and their total order $q$ is at most $d/2$
in the first case and less than $2m_i+r=o(k)$ in the second.
Restore the cuts of all unchosen subtrees.

Use $r$ paths from (ii), fixing each chosen predecessor to the start of
its path and mapping the first one or two vertices of the subtree along it.
Discard stars whose centres occur on these paths. Only the last vertex
of a path can be such a centre, so the number $t'$ of surviving stars
satisfies
\[
 q+t'\ge q+t_i-r\ge m_i+t_i=d_i.
\]
Reserve all paths and surviving centres.
From each endpoint in $Q_j$, grow the rest of the subtree
greedily within $A_j$ alone. Several paths may end in the same set. Even an endpoint
in $B_j$ has at least $|A_j|-e$ choices before exclusions. The total
order $q$ plus $o(k)$ reserved vertices is below this bound.

\emph{Filling the source set.}
In either case the remaining tree has order at least $d/2-o(k)$,
and removing one vertex per surviving star will bring its order down
to at most $|Q_i|$. Denote the predecessors' colour by $X$ in (ii),
and choose either colour as $X$ in (i). For each surviving star choose
a vertex in the remaining tree of the opposite colour at distance at
least five in $T$ from the original marks, the fixed predecessors and
all previously chosen vertices. Both colours have linear size in the
remaining tree by the colour bound above, since it has at most
$\ell+o(k)$ leaves. The forbidden neighbourhoods have order $o(k)$ by
the path count, as we choose only $o(k)$ vertices. Each chosen vertex
still has both neighbours, since the only cuts were at predecessors
or leaves.
Map it to the star centre and fix its neighbours to the two leaves
of that star. These images and those of the predecessors are distinct
by the choice of path starts.

In the remaining forest assign the vertices of $X$ and every parent of
an erased leaf to $A_i$. This fits since each original colour has
size at most $(k+\ell)/2$ and $\ell=o(k)$. Distribute the other
vertices within the two capacities. No edge requires two images in
$B_i$. All fixed images in $Q_i$ belong to $A_i$, and their preimages
are independent and have no original branching neighbour by separation.
Since there are only $o(k)$ fixed images, Lemma~\ref{lem:fill} embeds
the forest in $Q_i$. Restoring any erased leaves at their high parents
completes the embedding.
\end{proof}

Apply Lemma~\ref{lem:extract} with $X=V(G)$. The high vertices have
zero degree shortfall and Lemma~\ref{lem:aggregate} supplies the bound
on surplus sets. We obtain disjoint blocks $P_i=A_i\cup B_i$ of
uniform tolerance $o(1)$, now with
$B_i\subseteq O$, covering all but $o(n)$ vertices. As each block has
order $k+o(k)$, their number satisfies $s\sim n/k\to\infty$.
\subsection{Completing the embedding in nearly balanced blocks}
\label{subsec:few-completion}

A block can be short of vertices on both shores, even after we set aside
the exposed leaves of a maximum matching. Moving a subtree consisting of
whole matched pairs relieves both shortages at once. We first find a
block from which sufficiently many such subtrees can reach other blocks,
allowing for part of the shortage to be met locally.

\begin{lemma}\label{lem:few-completion}
Suppose that $\ell=o(k)$ and that $G$ satisfies the median condition
at $k$ but no proper nonempty induced subgraph of $G$ does.
Let $P_i=A_i\cup B_i$, $1\le i\le s$, be disjoint
blocks of uniform tolerance $o(1)$ covering all but $o(n)$ vertices
of $G$, with $s\to\infty$, $A_i\subseteq H$ and $B_i\subseteq O$.
Then $G$ contains $T$ for all sufficiently large $k$.
\end{lemma}

\begin{proof}
Since $D=d-2K\le\ell$, we have $K\sim k/2$. Trim every shore to the
common size $h$ given by the minimum of $\lfloor k/2\rfloor$ and all
shore sizes. Keep the same notation for the blocks, and put
$R=V(G)\setminus\bigcup_i P_i$ after trimming. We still have
$s\sim n/k$ and $|R|=o(n)=o(Ks)$. Each vertex of $A_i$ misses at most
$e=o(K)$ vertices in $P_i$, and each vertex of $B_i$ misses at most $e$
in $A_i$, counting the diagonal as missing. Put
\[
 \delta=d/2-h,\qquad
 L=\lfloor\delta\rfloor+1=K+1+\lfloor D/2\rfloor-h,\qquad p=2048 .
\]
Thus $1\le L=o(K)$. Each vertex of $A_i$ has at least $2\delta$
neighbours outside $P_i$. We shall arrange that neither shore lacks
more than $L$ places before moving any pairs.

\emph{A cut at one block.}
Fix $P=P_i=A\cup B$. Let $C$ be the set of high vertices outside $P$
with fewer than $0.3K$ neighbours outside $P$, and let $c=|C|$.
Every such vertex has more than $k-0.3K-h>K/2$ neighbours in each of
$A,B$. Also $C\subseteq R$, since the minimum degree across the shores
of every other block exceeds $0.95K$.

We set a lower bound $g=g_i$ on the number of pairs to move.
Moving a pair assigned across the shores frees one place on each.
We can also use $C$ for the shortage on $A$, but each path to
another block may use up to six vertices of $C$. We therefore
seek subtrees of at least $p$ pairs per path. A small cut will let
us cover a remaining shortage on $B$ by finding outside vertices
with two free neighbours in $A$ (Figure~\ref{fig:exit}).
If $c\ge 2L$, take $g=0$.
Otherwise put
\[
 X=P\cup C,\qquad U=O\setminus B,\qquad E=H\setminus X .
\]
Let $m$ be the maximum number of vertex-disjoint paths of the forms
$X E$ and $A U E$, where consecutive letters denote adjacent vertices
of the indicated sets. If $m\ge 0.01K$, take $g=L$.

When $m<0.01K$, take $g=\max\{0,L-c\}$. In this case we also need
the following information on the outside neighbours of $A$. By Menger's
theorem there are sets $F_X,F_U,F_E$ in the three respective classes,
of total size $m$, meeting every path of the two forms. Indeed, orient
the allowed edges from $X$ to $E$, from $A$ to $U$ and from $U$ to $E$,
with unit vertex capacities including the endpoints. Let $U'$ be the
neighbours of $A\setminus F_X$ in $U\setminus F_U$.
Delete $(X\setminus F_X)\cup U'$ from $G$. This deletes some vertex
of $A$ and leaves vertices of another block's high shore. No vertex of
$E\setminus F_E$ loses a neighbour, by the two path restrictions.
Thus at most $h+c+|F_E|$ high vertices are deleted or cease to be high.
For $a$ deletions and at most $b$ high vertices lost, minimality
gives $n/2-b<(n-a)/2$ for this proper nonempty remainder. Hence
\[
  2h+c-|F_X|+|U'| < 2(h+c+|F_E|).
\]
All neighbours outside $P$ of vertices of $A\setminus F_X$ belong to
$Z=C\cup F_E\cup F_U\cup U'$. Consequently
\begin{equation}\label{eq:few-outside}
 2\delta\le |Z|<2c+3m<0.04K .
\end{equation}

Whenever $g>0$ we have $m\ge\lceil g/2\rceil$. In the small-cut case
this follows from $3m>2(\delta-c)\ge 2(g-1)$ and integrality, even
when $g=1$.
Choose $\lceil g/2\rceil$ disjoint paths as above. For each starting
in $C$, prepend a fresh neighbour in $B$, avoiding all previously used
vertices. There are more than $K/2$ choices and only $o(K)$ exclusions.
Only a path of the form $CE$ can require this extra edge.
We now have disjoint paths of length at most two from $P$ to high
vertices with at least $0.3K$ neighbours outside $P$.

\emph{Reaching another block.}
An exit from $P_i$ is a path of length at most six from $P_i$ to
another block with all internal vertices in $R$. We claim that some
$i$ has $g_i=0$ or admits
\[
 r_i=\left\lceil g_i/(p-6)\right\rceil
\]
vertex-disjoint exits starting on the same shore. Suppose otherwise.
For each $i$ take a maximal disjoint family of exits allowing both
shores. Its vertex set $W_i$ satisfies
\[
 |W_i|\le 14(r_i-1)<14g_i/2042.
\]
Every walk of length at most six from $P_i$ to another block meets
$W_i$. Otherwise, stopping at the first other block, starting at the
last visit to $P_i$ and erasing loops gives an additional exit.

Discard the short paths from $P_i$ meeting $W_i$, losing at most
$|W_i|$ paths. Each remaining path avoids every other block.
We make these paths disjoint across blocks by growing their prefixes
from their initial vertices. In each of two rounds every unfinished
path proposes its next vertex. If a proposal meets an old prefix,
discard the proposing path alone for that collision. If proposals
from different blocks coincide, discard both paths. Decide all collisions simultaneously using every
prefix present at the start of the round, including completed paths,
and every proposal, even one discarded in that round. Extend the
surviving unfinished prefixes by their proposed vertices.

For each path from $P_i$ discarded in a round, the other path's
\emph{old} prefix must meet $W_i$. Indeed, the new vertex on the
$i$-path avoids $W_i$. Following the extended prefix and then the
other path backwards from the collision would otherwise give a walk
of length at most four avoiding $W_i$. The old prefixes were disjoint,
so at most $|W_i|$ of them can cause such losses at $i$. Each has at
most three vertices including its possible extension and thus meets
at most three of the originally disjoint paths from $P_i$. Including
the initial discard, the number of survivors at $i$ is at least
\[
 \lceil g_i/2\rceil-(1+2\cdot3)|W_i|>0.38g_i .
\]

For each surviving path from $P_i$, count every neighbour of its last
vertex outside $P_i\cup W_i$ with weight $1/g_i$. There are at least
$0.3K-|W_i|$ such neighbours, all in $R$ by the walk observation.
At a counted vertex $z$ choose a contributing block $i$ with least
$g_i$. If surviving paths from $P_i$ and $P_j$, $j\ne i$, both count
$z$, joining their last vertices through $z$ gives a walk between
blocks of length at most $2+2+2=6$. The path
from $P_i$ and $z$ avoid $W_i$, so the path from $P_j$ meets $W_i$.
By disjointness there are at most $|W_i|$ such paths from other blocks.
The weight at $z$ is at most
$(\lceil g_i/2\rceil+|W_i|)/g_i\le 1+14/2042$. Hence
\[
 (1+14/2042)|R|
 \ge \sum_i 0.38(0.3K-|W_i|)>0.11 Ks
\]
for large $k$, contradicting $|R|=o(Ks)$. This proves the claim.

\emph{Choosing subtrees at matched pairs.}
Fix the block supplied by the claim and again suppress its index.
Choose a maximum matching exposing only leaves. Set aside these $D$
leaves and contract the matched edges to form a tree on $K$ nodes.
Root it at a centroid. Its branches have
at most $K/2$ nodes each. Divide them into two groups of at least
$K/4-1$ nodes each by accumulating branches until first reaching
$K/4$. Select a group containing the parents of at most
$\lfloor D/2\rfloor$ exposed leaves, counted with multiplicity.

We assign each retained vertex a shore, allowing edges within $A$ but
none within $B$. Assign both vertices of the centroid pair to $A$.
On the unselected group assign to $A$ exactly the vertices in a
minimum cover of $T$ avoiding leaves. This gives one vertex per pair
and includes every exposed leaf's parent in that group. On the selected
group use the original bipartition of $T$, with the orientation still
to be chosen. If a parent of an exposed leaf is assigned to $B$, move
it to $A$. Thus at most $1+\lfloor D/2\rfloor$ pairs use $A$ twice.

Write $r$ for the number of subtrees we move and $q$ for the number
of pairs in them. If $g=0$, take $r=q=0$, choose either orientation
and proceed directly to the two shortfalls below.
For $g>0$ mark the centroid and each pair containing a vertex of
original degree different from two or a parent of an exposed leaf.
Only $O(\ell)$ nodes are marked, and every unmarked node has degree
two. The sum of the degrees at the marks is $O(\ell)$, by the degree
sum in the contracted tree. Hence only $O_p(\ell)=o(K)$ nodes are
within distance $p+2$ of a mark.

Traverse the selected branches from the root, following every child
until reaching a node farther than $p+2$ from every mark. At each such
first node keep the node itself and provisionally cut off the subtree
at its unique child, stopping the descent there. All leaves
of the contracted tree are marked. Each cut removes at least $p$
pairs, beginning with a chain of $2p$ original degree-two vertices.
The retained nodes of the selected group are either near a mark or
responsible for one cut. Thus the removed subtrees together contain
at least $(K/4-1-o(K))/2$ pairs. Each has a distinct attachment
vertex in its retained parent pair. These vertices are mutually
nonadjacent, since the parent nodes are incomparable. Group the
subtrees by the original colour of the attachment vertex and take
the group containing more pairs, breaking ties arbitrarily.
These candidates contain more than $0.05K$ pairs. Orient the selected
group so their attachments lie on the starting shore of the exits.
No attachment changes shore in the parent adjustment above.

If a candidate contains at least $L$ pairs, use it alone.
This removes both shortfalls regardless of the vertices of $C$
used on its exit. Otherwise choose candidates until their pair
counts $q_j$ first satisfy
\[
 q-6r=\sum_j(q_j-6)\ge g .
\]
This allows for the loss of up to six vertices of $C$ per exit.
It is possible since each $q_j\ge p$ and $g=o(K)$. Here
$q<g+L+6r=o(K)$ since the last addition has fewer than $L$ pairs.
In either case $r\le\lceil g/(p-6)\rceil$.
Undo all cuts except those giving the chosen subtrees.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,thick,line cap=round,line join=round,
  v/.style={circle,fill=ink,inner sep=1.65pt},
  o/.style={circle,draw=ink,fill=white,inner sep=1.9pt}]
\foreach \x/\a/\b in {0/A/B,8/A_j/B_j}{
  \draw[ink,fill=ink!5,rounded corners=3pt]
    (\x,.4) rectangle +(3.2,1.1) (\x,-1.5) rectangle +(3.2,1.1);
  \node at (\x+1.6,1.8) {$\a$}; \node at (\x+1.6,-1.8) {$\b$};}
\foreach \s/\l/\t in {1/Z/B,-1/C/A}{
  \node[o,label=left:{$\in\l$}] (c) at (-1.35,.95*\s) {};
  \foreach \y in {.68,1.22} \draw[ink] (c)--(.55,\y*\s) node[v] {};
  \node[font=\footnotesize,align=center] at (-1.35,1.75*\s) {frees a place\\in $\t$};}
\node[font=\footnotesize] at (5.6,1.32) {exit through $R$};
\node[font=\footnotesize,align=center] at (5.6,.2) {each pair moved frees\\a place in $A$ and in $B$};
\draw[teal,very thick] (2.6,.85)--(4.7,.85)--(6.5,.85)--(8.45,.85)
  --(9.15,-.85)--(9.85,.85)--(10.55,-.85);
\foreach \x in {4.7,6.5} \node[o,draw=teal] at (\x,.85) {};
\foreach \x/\y in {2.6/.85,8.45/.85,9.15/-.85,9.85/.85,10.55/-.85}
  \node[v] at (\x,\y) {};
\end{tikzpicture}
\caption{Repairing $P=A\cup B$ in the small-cut case. On the right,
a subtree leaves $P$ along an exit and continues across another block.
On the left, a centre in $Z$ saves a place in $B$ and one in $C$ saves
a place in $A$. Each has two neighbours in the opposite shore.
The two centres are distinct, although $C\subseteq R\cap Z$.}
\label{fig:exit}
\end{figure}
Take $r$ disjoint exits from the specified shore and map the
attachments to their initial vertices. Along each exit place the
first vertices of the corresponding chain, one per edge. From its
endpoint grow the rest of that subtree across the shores of the
arrival block, including its exposed leaves. Reserve all paths
before doing so. Figure~\ref{fig:exit} illustrates this move and the
two local adjustments below. For a single subtree either colour contains at most
$K/2+D$ vertices, as every pair contributes one to each. In the
accumulation case the entire demand is at most $2q+D=o(K)$, even
if every exit reaches the same block. Hence the cross degree above
$0.95K$ suffices for greedy placement in either orientation.
At most $6r$ vertices of $C$ have been used, all on exits.

\emph{The two shortfalls.}
Let $t$ count the pairs assigned twice to $A$ \emph{among the remaining
pairs}. Some adjusted parents may have gone to other blocks, but the
centroid stays, so $1\le t\le 1+\lfloor D/2\rfloor$. The other
$K-q-t$ pairs use one place on each shore. Each of the $t$ pairs
uses one extra place in $A$ and one fewer in $B$. Thus the shortfalls are
\[
 p_A=(K-q+t-h)_+,\qquad p_B=(K-q-t-h)_+,
 \qquad 0\le p_B\le p_A\le (L-q)_+ .
\]
We place $p_A$ vertices assigned to $A$ and $p_B$ assigned to $B$
outside $P$, fixing both neighbours of each in the opposite shore.
For $q\ge L$ there is nothing to do.

For $q<L$ choose the required centres in the retained selected group.
There are at least $K/4-1-q$ pairs there, each originally contributing
one vertex of each colour. Choose centres at mutual distance at least
five in $T$ and at distance at least five from the centroid pair, all
attachments in use, all original vertices of degree different from
two and all parents of exposed leaves. This excludes only $o(K)$
vertices, even as we choose the centres. Indeed, a set of $a$ vertices
in $T$ has at most $(2b+1)a+b(\ell-2)$ vertices within distance $b$,
by growing the distance layers and charging excess branching to
$\sum_v(d_T(v)-2)_+=\ell-2$. Thus each centre has two retained
neighbours of the required opposite type.

If $c\ge 2L$, take distinct vertices of $C$ for all centres and fix
their neighbours greedily in the appropriate shores, using the degree
bound $K/2$ and only $o(K)$ places. Otherwise $q<L$ forces the
small-cut case, since $g=L$ would require $q\ge L$. If $g=0$ then
$c\ge L$ and $r=0$. If $g>0$ we accumulated subtrees, so
$q-6r\ge g=L-c$. In both cases at least $c-6r\ge L-q\ge p_A$
vertices of $C$ are free. Use $p_A$ of them for the first centres
and fix their neighbours in $B$.

In this small-cut case, if $p_B>0$, both shortfalls are positive and
$p_A+p_B=2\delta-D-2q$. Let $D'$ count the exposed leaves already
placed in other blocks. Before placing the $j$th of the $p_B$ centres
we have used at most
\[
  2q+D'+p_A+j-1\le 2\delta-(D-D')-1
\]
vertices outside $P$, since the $2q$ already include the new vertices
on the exits.
Each unused vertex of $A\setminus F_X$ has at least $2\delta$
neighbours in $Z$, so at least one is free even when $j=p_B$ and
$D'=D$. Only $o(K)$ places in $A$ are occupied and $|F_X|<0.01K$.
Thus more than $K/2$ vertices of $A\setminus F_X$ are available, whereas
$|Z|<0.04K$ by~\eqref{eq:few-outside}. Two of them have a common free
neighbour. Place the centre there and its two neighbours
at these vertices of $A$, repeating until all centres have been placed.

\emph{Filling the block.}
After removing the chosen subtrees and the exterior centres, at most
$h$ vertices are assigned to each shore and no edge needs two images
in $B$. Only the $r$ attachments and the $2(p_A+p_B)$ neighbours of
centres have fixed images in $P$. These $o(K)$ vertices are independent
in the remaining forest and none is adjacent to an original branching
vertex, by the separation conditions. Lemma~\ref{lem:fill} embeds the
forest in $P$ with these images. Every exposed leaf still set aside
has its parent in $A$, since the exterior centres avoid all these
parents. Restore the leaves successively at those high vertices in $G$.
\end{proof}

The blocks obtained above satisfy the hypotheses of
Lemma~\ref{lem:few-completion},
contradicting the absence of $T$. This proves Proposition~\ref{prop:few}.
\begin{proof}[Proof of Theorem~\ref{thm:exact}]
In a sequence of counterexamples with $\bw(T)=o(k)$ pass to a
subsequence on which $\ell/k$ converges. A positive limit contradicts
Proposition~\ref{prop:many}, and a zero limit contradicts
Proposition~\ref{prop:few}.
\end{proof}

\section{Consequences and concluding remarks}\label{sec:conseq}
\subsection{Local conditions}
There are fixed $R\ge1$ and $\eta>0$ such that, for all large $k$,
the conclusion of Theorem~\ref{thm:exact} holds whenever every radius-$R$
ball in $T$ has at most $\eta k$ vertices. Otherwise for every $i$ there is a counterexample
with $R=i$, $\eta=1/i$ and $k$ arbitrarily large. All fixed-radius
balls then have sublinear order, contrary to
Theorems~\ref{thm:exact} and~\ref{thm:decomp}.

In particular, $\ell\le\eta k/(2R)$ suffices. In a tree rooted at the
centre of the ball each level beyond the root has at most $\ell$
vertices, since these have distinct descendant leaves.
For fixed $q\ge2$ put $B=\sum_{d_T(v)>q}d_T(v)$. If $b_i$ is the
contribution of level $i$ to $B$, successive level sizes satisfy
$L_{i+1}\le q L_i+b_i$. Every such ball therefore has size at most
$\sum_{i=0}^R q^i+B\sum_{i=0}^{R-1}q^i$. A sufficiently small linear
bound on $B$ suffices for each fixed $q$.

\subsection{A random tree in every host}
Choose a uniform tree of order $d=k+1$ in any of four models, namely
labelled trees, rooted or unrooted unlabelled trees, or rooted ordered trees.
With probability $1-O_A(k^{-A})$ for every fixed $A>0$, the chosen tree
embeds in \emph{every} median host. Only the tree is random.
For more precise results on maximum degree in the labelled and unlabelled
models see Carr, Goh and Schmutz \cite{CGS} and Goh and Schmutz \cite{GS}.
Here elementary tail bounds suffice.
By Corollary~\ref{cor:degree} it suffices to bound the probability
that the maximum degree reaches $t=\lfloor k^c\rfloor+1$.
In the uniform labelled model the Pr\"ufer word gives
\(\Pr(\Delta\ge t)\le d\binom{d-2}{t-1}d^{1-t}\le d(e/(t-1))^{t-1}\).

For both uniform unlabelled models let \(r_j\) count rooted unordered types. By Otter's estimate \cite{Otter} (see also \cite[\S1]{GJW}), \(r_j\sim C\rho^{-j}j^{-3/2}\) with \(0<\rho<1\). Give weight \(u\) per child of the root alone. For fixed \(1<u<1/\rho\), the multiset of root branches gives
\[
 F(\rho,u)=\rho\prod_{j\ge1}(1-u\rho^j)^{-r_j}<\infty.
\]
The logarithm of the product is at most \(u\sum_j r_j\rho^j/(1-u\rho)\). Rooting at a maximum-degree vertex bounds the number of unrooted types with maximum degree at least \(t\) by \(F(\rho,u)\rho^{-d}u^{-t}\). Each unrooted tree admits between one and \(d\) distinct rootings. Thus the unrooted model has at least \(r_d/d\) outcomes. For the rooted model we multiply the preceding upper bound by \(d\) and divide by \(r_d\). In either uniform model the failure probability is \(O(d^{5/2}u^{-t})\). 

For uniform rooted ordered trees reroot at a high-degree vertex, marking the old root corner so that the operation can be reversed. Each plane tree has at most \(2(d-1)\) corners. Root degree at least \(t\) has generating function \(zP(z)^t/(1-P(z))\), \(P=z/(1-P)\), of value \(2^{-t-1}\) at \(z=1/4\). The coefficient bound times the corner factor divided by the Catalan count gives \(O(d^{5/2}2^{-t})\).

\subsection{How much degree growth is possible?}
Fix any function $f\colon\N\to[2,\infty)$. The decomposition in
Theorem~\ref{thm:decomp}\,\textup{(iv)} holds uniformly for all $k$-edge
trees with $\Delta(T)\le f(k)$ if and only if $f(k)=k^{o(1)}$.
Here the $o(kn)$ deletion bound must be uniform in both the tree
and the host order.
Indeed, in this range every ball of fixed radius $r$ has at most
$1+f(k)+\cdots+f(k)^r=k^{o(1)}$ vertices. Conversely, if
$f(k)\ge k^a$ for some fixed $a>0$ and infinitely many $k$, choose
an integer $h>1/a$. For these $k$, take the first $k+1$ vertices in
breadth-first order of a tree with $\lceil(k+1)^{1/h}\rceil$ children
at each vertex. The resulting tree has height at most $h$ and maximum
degree at most $\lceil(k+1)^{1/h}\rceil+1\le f(k)$ for large $k$.
One ball of radius $h$ contains the whole tree along this subsequence.
For the other values of $k$ we may take paths.

A fixed deletion allowance changes the answer. For each small fixed
$\eps>0$, consider graphs with
$e(G)\ge\eps kn$ that omit $T$. Ask to delete at most $\eps e(G)$
edges so every component has a cover of size at most $3k$.
Theorem~\ref{thm:decomp} gives this conclusion for
$\Delta(T)\le k^{a(\eps)}$ for some $a(\eps)>0$ and large $k$.
Otherwise take increasing counterexamples with exponents $1/i$.
Every fixed-radius ball then has sublinear order.

\emph{Can one take $a(\eps)=c_0\eps$ for some absolute $c_0>0$?}
This would be best possible up to a constant. For $0<\eps\le1/4000$
put $h=\lfloor1/(2000\eps)\rfloor$ in the breadth-first construction
above. This gives height at most $h$ and maximum degree at most
$k^{5000\eps}$ for large $k$. Use the chain of layers from
Section~\ref{sec:layers} with $b=\lfloor k/(2h+2)\rfloor$.
Then $n\le13k$, $b\ge k/(3(h+1))$ and
$e(G)=(n-b)b\ge nb/2$. Hence $e(G)\ge\eps kn$ but
$\eps e(G)\le13\eps kb<b^2/16$, too little for the required decomposition.

One cannot simply impose bandwidth at most $c_0\eps k$ instead.
We adapt the regular-graph obstruction in \cite[p.~3]{Pok}. Adding cliques will meet the density requirement while leaving too little of the deletion budget for the regular graph.
Take an $r$-regular graph of girth greater than $6k$ on $m$ vertices,
where $r=\lfloor8\eps^2k\rfloor$ and $m$ can be arbitrarily large.
For existence, start with $K_{r+1}$ and repeatedly replace each
vertex by copies indexed by binary vectors on the edges. Lift each
edge to a matching by flipping its coordinate. The girth increases
because a cycle no longer than the old girth would project to a
nonbacktracking closed walk of that length, hence a shortest cycle,
which flips each of its coordinates once. Take disjoint copies as needed.

Adjoin $\lfloor3\eps m/k\rfloor$ copies of $K_k$.
The resulting graph omits the $k$-edge tree obtained by extending
one edge of a star of degree $r+1$ to a path. This tree has bandwidth
at most $r+1$ by listing the centre, the short arms and the path.
For fixed small $\eps$, as $k$ grows with $m/k\to\infty$,
\[
 \frac{n}{m}\to1+3\eps,\qquad
 \frac{e(G)}{km}\to 4\eps^2+3\eps/2 .
\]
The density condition holds. A cycle of length greater than $6k$
needs more than $3k$ cover vertices, so the regular part must become
a forest. This requires at least $rm/2-m>\eps e(G)$ deletions.
Thus the bandwidth cutoff can be at most of order $\eps^2k$.

\section*{AI statement}
GPT-6.3 Astra, Claude Opus 5.5 and Gemini 4 Carbon assisted with this work. Their contributions included developing and checking the proofs, preparing the manuscript and reviewing the mathematical arguments. The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}